\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathpazo}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The prescribed codimension-two pairing on surface fibrations: positive summands and the Chow remainder},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Algebraic cycles and surface fibrations; CC BY 4.0},pdfkeywords={Hodge standard conjecture, algebraic representatives, prescribed intersection pairing, Chow group, surface fibration, Lefschetz pencils, positive characteristic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\im}{\operatorname{im}}

\DeclareMathOperator{\Bl}{Bl}

\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.6em}
\title[Prescribed pairings on surface fibrations]{The prescribed codimension-two pairing on surface fibrations:\texorpdfstring{\\}{ }positive summands and the Chow remainder}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Let $X$ be a smooth projective threefold in positive characteristic, with
universally trivial rational zero-cycles, fibred over the projective line
with smooth geometric generic surface of vanishing first cohomology.
For the prescribed negative-cup-product class on $\operatorname{Ab}^2(X)$,
we identify positive horizontal and vertical parts and an actual Chow
remainder. For every parameter curve $C$, the remainder is the zero-cycle
group of the generic surface over $k(t)(C)$ modulo all classes defined
over $k(t)$. It is represented by a fixed complementary abelian
subvariety, and its realization is the parabolic cohomology of the
orthogonal complement to generic divisor classes. The vertical formula
retains every fibre multiplicity, and its equality case proves strict
positivity on the numerical image. Universal rational triviality of the
geometric generic zero-cycles makes the remainder vanish and proves
ampleness of the prescribed class. Conversely, high-degree pencils can
retain the entire original prescribed form in their remainder, with
only the known positive base-curve summand added by blowing up. An
integral square-six example gives a nonzero Chow remainder despite
geometric homological vanishing on the generic surface. No general sign for the
remainder is asserted.
\end{abstract}
\maketitle
\section{Introduction}

Let $X$ be a smooth projective threefold over an algebraically closed
field of positive characteristic. Suppose that its rational zero-cycles
are universally trivial. The algebraic representative
$A_X=\operatorname{Ab}^2(X)$ then carries a specified nondegenerate
N\'eron--Severi class $\theta_X$: under the Bloch identification of its
Tate module with $H^3(X,\Q_\ell(2))$, its alternating form is negative
cup product. The existence of this class and its associated isogeny are
known; its ampleness is a separate question
\cite{ACMV2025,Wittenberg2026}. This is an incidence question related to the numerical codimension-two
Hodge standard conjecture of Grothendieck \cite{Grothendieck1969}.

A surface fibration $b:X\to\PP^1$ gives geometric families with which to
test that question. Divisors on the geometric generic surface give
horizontal families. Divisors on components of special fibres give
vertical families. We prove that their numerical images have positive
forms for the specified class, identify the complete quotient by these
images in actual Chow groups, and determine its full cohomological
realization. We also show precisely how a high-degree pencil can leave
the original form inside that quotient. Thus the same description gives
a positive result when the remainder vanishes and a limitation when it
does not.

\subsection{The actual quotient and its prescribed form}
Write $K=k(t)$ and $S=X_K$. Assume that $S$ is smooth and geometrically
integral and that $H^1(S_{\overline K},\Q_\ell)=0$. For a pointed smooth
projective connected curve $(C,o)$ let
\begin{equation}\label{disp:introduction:01}
 M_C=\Pi_1^C N^2(C\times X),\qquad
 q_C(z,w)=\deg_{C\times X}(zw),
\end{equation}
where $N^i$ denotes rational numerical cycles and $\Pi_1^C$ is the middle
Chow projector of the curve. The entire space $M_C$, not just a chosen
family, identifies with $\operatorname{Hom}^0(J(C),A_X)$. Its form is
\begin{equation}\label{intro:specified-form}
 q_C(F,F)=2\deg_C(Fa_C)^*\theta_X,
\end{equation}
where $a_C$ is the pointed Abel map. This normalization fixes both the
sign and the factor two.

Define
\begin{equation}\label{intro:actual-remainder}
 \mathcal R_C(S/K)=
 \frac{\CH_0(S_{K(C)})_{\Q}}
 {\operatorname{im}\bigl(\CH_0(S)_{\Q}
                    \longrightarrow\CH_0(S_{K(C)})_{\Q}\bigr)}.
\end{equation}
All constant zero-cycles are divided out. The form on this quotient will
come from a unique orthogonal lift to $M_C$, rather than from an
intersection of zero-cycles on $S$.

\begin{theorem}[Structure of the prescribed remainder]\label{intro:structure}
Under the preceding hypotheses, the actual horizontal and vertical
families define positive definite, mutually orthogonal spaces $H_C,V_C$
and an exact sequence
\begin{equation}\label{disp:introduction:02}
 0\longrightarrow H_C\perp V_C\longrightarrow M_C
 \longrightarrow\mathcal R_C(S/K)\longrightarrow0.
\end{equation}
There are abelian subvarieties $A_g,A_r\subset A_X$, independent of $C$,
such that addition is an isogeny $A_g\times A_r\to A_X$, the prescribed
class has zero cross term, and
\begin{equation}\label{disp:introduction:03}
 \theta_X|_{A_g}\text{ is ample},\qquad
 \mathcal R_C(S/K)\simeq\operatorname{Hom}^0(J(C),A_r).
\end{equation}
Under the second identification, the quotient form is
$2\deg_C(Fa_C)^*(\theta_X|_{A_r})$. It is nondegenerate, without an
asserted sign. The natural map to the analogous Chow quotient after
any algebraic extension of $K$ is injective.

On a suitable smooth open $U\subset\PP^1$, let $\mathcal D$ be the
subsystem of $R^2b_{U*}\Q_\ell$ spanned by generic divisor classes, and
put $\mathcal T=\mathcal D^\perp$. Then
\begin{equation}\label{disp:introduction:04}
 V_\ell A_r\simeq H^1_!(U,\mathcal T)(2),\qquad
 H^1_!=\im(H^1_c\to H^1),
\end{equation}
with the negative cup pairing specified by $\theta_X$.
\end{theorem}

This combines Theorem~\ref{rem:chow-sequence},
Proposition~\ref{rem:abelian-complement} and
Theorem~\ref{rem:full-realization}. Its actual Chow formulation depends
on proving the complete kernel before passing to numerical equivalence.
In particular, the quotient is finite dimensional under the stated
hypotheses, although it is defined using rational equivalence over a
function field.

For an ample $H= a[o]+h$ on $C\times X$, put
$P_H^2=\ker(H\cdot:N^2\to N^3)$ and
$P_h^1(X)=\{d:\deg_X(h^2d)=0\}$. The complete primitive form is
\begin{equation}\label{intro:full-splitting}
 P_H^2(C\times X)=
 ([o]-h/a)P_h^1(X)\ \perp\ H_C\ \perp\ V_C\ \perp\mathcal R_C(S/K).
\end{equation}
The first three summands are positive. Consequently its negative index
equals that of the prescribed remainder. This is an identity locating
any possible negative directions; it supplies no negative vector and
does not bound the index of the last summand.

\subsection{When the remainder disappears}
The signs of the geometric pieces admit direct formulas. Horizontal
pairings are the tensor product of two negative divisor-index forms,
followed by the simultaneous Galois projector. On a smooth alteration
$u:X'\to X$ of degree $e$ on which the relevant fibres have strict
normal crossing support, write a complete fibre as $\sum_i m_iE_i$
and a pulled-back vertical cycle as $\sum_i(1_C\times i_i)_*D_i$,
with mixed divisors $D_i$ on $C\times E_i$.
The vertical identity is
\begin{equation}\label{intro:vertical-formula}
 e\,q_C(R,R)=-\sum_{t}\sum_{i<j}m_im_j
 \deg\left(
  \left.\frac{D_i}{m_i}\right|_{C\times(E_i\cap E_j)}
  -\left.\frac{D_j}{m_j}\right|_{C\times(E_i\cap E_j)}
 \right)^2.
\end{equation}
Every fibre component, including those with $D_i=0$, is retained. The
right side proves nonnegativity. Strictness on the numerical image
requires an additional equality argument: the zero-square differences
glue in first cohomology, and weighted top-degree specialization shows
orthogonality to every mixed test. This argument remains valid when a
nonzero remainder is present.

If the geometric generic surface has universally trivial rational
zero-cycles, Theorem~\ref{pos:geometric-sign} proves that $X$ has the
same property and that every mixed class is the sum of an actual
horizontal and an actual vertical class. Thus every
$\mathcal R_C(S/K)$ vanishes, and $\theta_X$ is ample. More generally,
the vanishing of $H^1_!(U,\mathcal T)$ suffices; this includes both
$\mathcal T=0$ and a constant $\mathcal T$. Ampleness does not remove a
possible purely inseparable kernel of $\phi_{\theta_X}$. Principality
uses the stronger prime-to-$p$ coefficient hypothesis stated in
Theorem~\ref{pos:geometric-sign}(iv).

\subsection{What a high-degree pencil retains}
The converse limitation can be stated without hypothesizing a negative
cycle. Let $B$ be any smooth projective threefold with universally
trivial rational zero-cycles, and let $h$ be very ample. For every
$m\ge4$, Theorem~\ref{pen:main} gives a nonempty Zariski open set of
pencils in $|mh|$. If $D$ is the smooth base curve and
$X=\Bl_D B\to\PP^1$ the resolved pencil, then its geometric generic
Picard group comes from $B$, both geometric positive images vanish, and
\begin{equation}\label{intro:pencil-remainder}
 \mathcal R_C(S/K)\simeq
 \operatorname{Hom}^0(J(C),\operatorname{Ab}^2(B))
 \ \perp\ \operatorname{Hom}^0(J(C),J(D)).
\end{equation}
The first form is exactly the original form prescribed by $\theta_B$;
the second is positive. Every actual mixed lift of a nonzero numerical
class from $C\times B$ survives in this Chow quotient and after
algebraic extension of $K$. For any finite list of such classes, its
whole Gram matrix is preserved, with no correction term
(Corollary~\ref{pen:gram-preservation}). The assertion concerns generic
surfaces of pencils in an open parameter set, not every closed member
of every pencil.

The independent construction in Proposition~\ref{ex:positive-six}
gives a rational total threefold, a genus-three curve, and an integral
mixed cycle of square $6$ whose generic-surface restriction is
homologically zero but whose actual remainder is nonzero. It makes
explicit why homological vanishing on the generic surface does not
erase the Chow quotient. Its positive square also separates this
phenomenon from a negative direction.

\subsection{Relation to existing results}
We separate the geometric pairing assertions from their established
inputs. Achter--Casalaina-Martin--Vial construct the relevant algebraic
representatives, comparison maps and prescribed class
\cite{ACMV2025}; Wittenberg's survey distinguishes its ampleness from
principality and records known cases \cite[\S3.5]{Wittenberg2026}.
Gorchinskiy--Guletskii's threefold motive decomposition already provides
an abelian middle summand under representability of zero-cycles
\cite[Theorem~8]{GG2012}. We use a direct family-level proof to expose
the actual Chow kernel needed for generic restriction, rather than
claiming a new abstract decomposition.

Guletskii proves relevant representability results for surface
fibrations by splitting generic divisor classes and localizing at bad
fibres \cite{Guletskii2009}. Vial constructs fibration summands and
motivic remainders under small-Chow-group hypotheses; his introduction
also explains why high pencils can have complicated fibre Chow groups
\cite{Vial2013}. The signed-incidence normalization and related
spectral methods have precedents: the contributed paper
\cite[Theorems A--C]{SignedIncidence2026} gives a factor test and a radical
criterion, including an equivalence with the numerical Hodge standard
conjecture for abelian varieties, not a proof of that conjecture. Its companion \cite[Theorem A, Corollary B]{SignedVariable2026}
identifies positive variable incidence factors of generic odd-dimensional
hyperplane sections under an algebraic Lefschetz-inverse hypothesis on
the ambient even-dimensional variety. These factors differ from the
relative zero-cycle quotient of a surface considered here.
Kahn's identity \cite[\S3.1, (3-7)]{KahnAlbanese} already expresses the
growth of the Albanese kernel of a surface over a curve function field
by a Hom group into its transcendental motive. With vanishing first
cohomology the rational Albanese-kernel part is the degree-zero part.
The comparison sought here is with the actual horizontal and
vertical images from the fixed total threefold, their prescribed
intersection form, and the full interior cohomology.

The generic Noether--Lefschetz mechanism is classical
\cite[Expos\'e XIX, Theorem~1.4]{SGA7II}. Our pencil proof records the
version and quantifiers needed for the actual restriction argument,
including characteristic two and a single finite-cover argument for
an open set of pencils. Ji's theorem about very general closed
hypersurfaces has different quantifiers \cite{JiNL}; we do not present
our use of generic pencils as an improvement of that theorem.

Chen \cite[Corollary~9.1]{Chen2027} publicly asserts codimension-two
numerical positivity in a scope that includes every curve product
considered here. We neither use that assertion nor assess its proof.
Our results identify the actual generic-fibre Chow quotient and its
geometrically defined kernel with their prescribed pairing, and show
that general high pencils preserve the original Gram form in the
quotient. The geometric positivity consequences are not claimed to
extend the scope of Chen's assertion.

The corrected height formula in \cite[Theorem B]{CorrectedHeight2026}
expresses the height as the signed ambient pairing minus the local
vertical Gram corrections for an even-dimensional Lefschetz pencil. This general correction principle, as well as the
abstract orthogonal lift, is not the novelty here: the present total
space is a curve product of a threefold, and we identify the complete
positive vertical summand of the kernel of actual generic restriction.

The contribution developed here is the simultaneous identification of
the actual quotient, the positive geometric images for the same
prescribed form, the complete interior-cohomology realization, and
the exact preservation of the original Gram matrix inside that
quotient. None of the cited abstract existence statements alone gives
these identifications with their specified pairings.

Our earlier work \cite{LiuLiuInertia} establishes the birational
invariance and generically finite monotonicity of numerical primitive
inertia on fourfolds, and positivity for uniruled fourfolds. The last
result already applies to a curve product when the threefold is uniruled,
including the positivity in our rational calibration example. Here we
retain the actual mixed Chow class and its prescribed Gram form, not
merely a bound for inertia. In our companion paper \cite[Theorems~1.2 and~1.4]{LiuLiuAmplification},
actual Chow retracts on an equivariant fourfold retain prescribed
primitive classes. Under its divisor Tate input, that paper computes
the exact negative index of the admissible pairing on homologically
trivial anti-invariant Chow classes of a generic threefold, with
vertical Schur correction \cite[(1.11)]{LiuLiuAmplification}.
By contrast, Corollary~\ref{pen:gram-preservation} below retains the
original mixed Gram matrix without correction in a surface zero-cycle
quotient. We neither identify the two remainders nor invoke the
companion paper's divisor Tate input. The present method proves a sign when the residual form is
controlled; a general surface fibration does not provide that control.

Section~\ref{sec:prescribed-pairing} fixes the complete Chow comparison
and normalization. The next section proves the positive blocks,
including the vertical equality case. Section~\ref{sec:chow-remainder}
constructs the quotient and its realization.
Section~\ref{sec:pencil-boundary} proves exact preservation for high
pencils, and Section~\ref{sec:positive-remainder-example} gives the
integral example.

\section{The prescribed class and complete curve tests}\label{sec:prescribed-pairing}

Throughout the paper, $k$ is an algebraically closed field of characteristic
$p>0$, and $\ell$ is a prime different from $p$. Unless a coefficient ring is
displayed, Chow groups, numerical groups and groups of homomorphisms have
rational coefficients. We write $N^i(Z)$ for cycles of codimension $i$ modulo
numerical equivalence and $\operatorname{Hom}^0=\operatorname{Hom}\otimes\Q$.
All intersection forms are rational; positivity refers to extension of
scalars to $\R$, never to an ordering of $\Q_\ell$.

\subsection{The zero-cycle hypothesis and its specified form}
For a smooth projective geometrically integral variety $B$, put
\begin{equation}\label{eq:universal-chow-zero}
 \mathrm{(UC)}\qquad
 \deg:\CH_0(B_F)_{\Q}\xrightarrow{\ \sim\ }\Q
 \quad\text{for every field extension }F/k.
\end{equation}
The quantifier over extensions is essential. Equality merely over $k$ is
not the hypothesis used below.

Let $B$ be a smooth projective integral threefold satisfying (UC), and put
$A=\operatorname{Ab}^2(B)$. Its algebraic-representative map on integral
algebraically trivial cycles is
$\Phi_B:\CH^2(B)_{\mathrm{alg}}\to A(k)$.
Established algebraic-representative results give a bijection $\Phi_B$ and
the Bloch isomorphism (see \cite[Propositions~7.12, 7.14 and~10.1]{ACMV2025})
\begin{equation}\label{eq:bloch-identification}
 \beta_B:V_\ell A\xrightarrow{\ \sim\ }H^3(B,\Q_\ell(2)).
\end{equation}
We use the specific class $\theta_B\in\NS(A)$ characterized by
\begin{equation}\label{eq:theta-prescription}
 e_{\theta_B}(x,y)
 =-\operatorname{Tr}_B\bigl(\beta_Bx\smile\beta_By\bigr).
\end{equation}
Its existence and the isogeny property of
$\phi_{\theta_B}:A\to A^\vee$ are inputs from
\cite[Theorem~12.12]{ACMV2025}; see
\cite[Proposition~3.1 and \S3.5]{Wittenberg2026} for this normalization.
These inputs assert neither the ampleness needed here nor the triviality
of the possible $p$-primary kernel. The existence of another polarization
on $A$ cannot replace \eqref{eq:theta-prescription}.

This section records a direct Chow-level interface with the established
class. Abstract curve or abelian middle summands already occur in
\cite[Theorem~8]{GG2012}. Signed-incidence and spectral criteria also have
precedents \cite{SignedIncidence2026}. We claim no priority for these
general constructions.

\subsection{A diagonal retraction}
\begin{lemma}\label{bridge:diagonal}
There are smooth projective integral surfaces $S_i$, morphisms
$j_i:S_i\to B$, a point $b\in B(k)$, and rational correspondences
$R_i\in\CH^2(B\times S_i)$ such that
\begin{equation}\label{eq:diagonal-retraction}
 \Delta_B=[b]\times B+\sum_i(1_B\times j_i)_*R_i
 \quad\text{in }\CH^3(B\times B).
\end{equation}
For every smooth projective connected curve $C$, each
$Z\in\CH^2(C\times B)$ satisfies the actual Chow identity
\begin{equation}\label{eq:curve-retraction}
 Z=\sum_i(1_C\times j_i)_*R_{i,C}(Z),
 \qquad R_{i,C}(Z)\in\Pic(C\times S_i)_{\Q}.
\end{equation}
Algebraic, rational $\ell$-adic homological and numerical equivalence agree
on $\CH^2(C\times B)_{\Q}$. Moreover $H^1(B)=H^5(B)=0$, $H^2(B)$ is
spanned by divisor classes, and $\Pic(B)_{\Q}=N^1(B)$.
\end{lemma}
\begin{proof}
Apply (UC) to the generic point of $B$, clear denominators, and use
localization to decompose the diagonal. Transpose so that the non-point
term is supported on $B\times D$ for a proper closed subset $D\subset B$.
Factoring components through resolutions of their images gives
\eqref{eq:diagonal-retraction}; this is the support factorization of
\cite[Lemma~3.1]{ACMV2025}. Resolution is needed only in dimensions at most
two. Lower-dimensional images can be padded by a projective space, placing
the correspondence at a point of the added factor.

Act on the $B$ factor. The point term factors through $\CH^2(C)=0$, giving
\eqref{eq:curve-retraction}. Numerical equivalence is preserved by these
correspondences: pair their image with a complementary cycle and move the
correspondence to its transpose. A numerically trivial $Z$ therefore maps
to numerically trivial divisors on the smooth varieties $C\times S_i$.
Those divisors are algebraically trivial rationally, by the divisor
theorem of the base \cite[Proposition~4.3]{TheoremBase}.
Pushforward in \eqref{eq:curve-retraction} proves that $Z$ is algebraically
trivial. The reverse implications through homological and numerical
equivalence are standard cycle-class compatibilities.

On cohomology the $R_i$ lower degree by two. The non-point terms annihilate
$H^1(B)$ and have divisor image in $H^2(B)$; the point term contributes in
neither degree. Duality gives $H^5(B)=0$. The reduced Picard variety is
zero, since its Tate module is zero. The rational divisor comparison then
gives $\Pic(B)_{\Q}=N^1(B)$. Nonreduced Picard structure adds no $k$-points.
\end{proof}

\subsection{The exact mixed Chow group}
Fix a pointed smooth projective connected curve $(C,o)$, write $t=[o]$, and
let $p_B,p_C$ be projections. The actual curve projector
$\pi_C^1=\Delta_C-[o]\times C-C\times[o]$ induces
\begin{equation}\label{eq:mixed-projector}
 \Pi_1 Z=Z-p_B^*Z_o-t\boxtimes(p_B)_*Z.
\end{equation}
Here $Z_o$ is a refined fibre pullback. A mixed class $W=\Pi_1W$ has
$W_o=0$ and $(p_B)_*W=0$. The normal line of a point of $C$ is trivial, so
a point-supported term has zero refined restriction even at that point.

An integral family $Z$ gives a pointed morphism
$c\mapsto\Phi_B(Z_c-Z_o)$ to $A$, hence a homomorphism
$F_Z:J(C)\to A$. We construct it integrally before tensoring the group of
homomorphisms with $\Q$. Tensoring the pointwise values in $A(k)$ first
would erase information, for example over $\overline{\F}_p$.

\begin{proposition}[Complete mixed Chow comparison]
\label{bridge:chow-comparison}
There is an exact sequence
\begin{equation}\label{eq:mixed-chow-exact}
 \begin{split}
 0\longrightarrow
 &\bigl(\Pic^0(C)(k)\otimes_{\Z}\Q\bigr)\otimes_{\Q}N^1(B)
 \xrightarrow{\ \boxtimes\ }\Pi_1\CH^2(C\times B)\\
 &\xrightarrow{\ F\ }\operatorname{Hom}^0(J(C),A)\longrightarrow0.
 \end{split}
\end{equation}
It identifies the full numerical mixed space:
\begin{equation}\label{eq:mixed-hom-identification}
 M(C,B):=\Pi_1N^2(C\times B)
 \xrightarrow{\ \sim\ }\operatorname{Hom}^0(J(C),A).
\end{equation}
For an actual mixed representative $W$, its cohomological correspondence is
\begin{equation}\label{eq:all-curves-bloch}
 W_* =\beta_B\circ V_\ell F_W
\end{equation}
under the canonical first-homology identification for $C$.
\end{proposition}
\begin{proof}
Choose a basis $d_j$ of $N^1(B)$, represented in rational Picard groups,
and cycles $e_i\in\CH^2(B)$ with $\deg_B(d_je_i)=\delta_{ij}$.
The operators
\begin{equation}\label{eq:chow-coefficient-tests}
 D_i(W)=(p_C)_*\bigl(W\cdot p_B^*e_i\bigr)\in\Pic(C)_{\Q}
\end{equation}
recover the exterior-product coefficients and have degree zero on mixed
$W$. They prove injectivity on the left. Exterior products have constant
zero fibre family and map to zero under $F$.

Suppose $F_W=0$. Clear denominators with an integral class in the image of
the integral projector. The group of homomorphisms of abelian varieties
is torsion-free, so its integral homomorphism is zero. Every $W_c$ is
algebraically trivial and $W_o=0$; integral injectivity of $\Phi_B$ gives
$W_c=0$ in integral Chow. After clearing the finitely many denominators
of the $R_i$, each divisor family $R_{i,C}(W)$ restricts trivially to every
fibre over $C(k)$. See-saw makes it the pullback of a line bundle on $C$
\cite[Corollary~4.17]{MilneAV}. Equation~\eqref{eq:curve-retraction}
expresses $W$ as a sum of exterior products. The tests
\eqref{eq:chow-coefficient-tests} force their coefficients to have degree
zero, proving exactness in the middle.

Choose an integral miniversal cycle $\Gamma\in\CH^2(A\times B)$ of degree
$m>0$, normalized by $\Gamma_0=0$, whose parameter morphism is $[m]_A$
\cite[\S1.3]{ACMV2025}. For $F:J(C)\to A$, put $f=Fa_C$, with $a_C$ the
pointed Abel map, and define
\begin{equation}\label{eq:actual-curve-family}
 z_f=\Pi_1(f\times1_B)^*\Gamma.
\end{equation}
Then $F_{z_f}=mF$. Division by $m$ proves surjectivity. Subtracting
$\sum_iD_i(z_f/m)\boxtimes d_i$ gives a normalized actual section;
uniqueness with $D_i=0$ proves its linearity.

Compatibility for arbitrary parameter curves is
\cite[Corollary~11.8, Remark~11.9, diagram~(11.2)]{ACMV2025}.
The abelian-parameter statement alone is not substituted for it.
Since $\beta_B$ is an isomorphism and the rational Tate functor is faithful
on homomorphisms, homological vanishing in the mixed group is equivalent
to $F_W=0$. Lemma~\ref{bridge:diagonal} now gives
\eqref{eq:mixed-hom-identification}.
\end{proof}

\subsection{Normalization and the complete primitive form}
\begin{lemma}[The miniversal normalization]\label{bridge:normalization}
For the preceding $\Gamma$,
\begin{equation}\label{eq:miniversal-divisor}
 \frac12(p_A)_*(\Gamma^2)=m^2\theta_B
 \quad\text{in }\NS(A)_{\Q}.
\end{equation}
For every morphism $f:C\to A$, the actual class
\eqref{eq:actual-curve-family} is numerically primitive for every ample
divisor on $C\times B$ and satisfies
\begin{equation}\label{eq:miniversal-curve-square}
 \deg(z_f^2)=2m^2\deg_C f^*\theta_B.
\end{equation}
No separability hypothesis on $f$ is required.
\end{lemma}
\begin{proof}
The miniversal compatibility
\cite[Proposition~11.10 and diagram~(11.6)]{ACMV2025} gives
$\Gamma_*=m\beta_B$. The degree-zero-in-$A$ K\"unneth component of
$\operatorname{cl}(\Gamma)$ is zero because each fibre is algebraically
trivial. Only its $(1,3)$ component $\kappa=\sum_i\alpha_i\otimes u_i$
can contribute to the divisor pushforward of its square. The product rule
for cohomological tensor products gives
\begin{equation}\label{disp:prescribed-pairing:01}
 (p_A)_*\kappa^2
 =-\sum_{i,j}\operatorname{Tr}_B(u_i\smile u_j)\alpha_i\wedge\alpha_j.
\end{equation}
Contraction of $\kappa$ is $m\beta_B$, up to the single common sign of the
Poincar\'e-duality convention. Evaluation on $x,y\in V_\ell A$ yields
\begin{equation}\label{disp:prescribed-pairing:02}
 -2m^2\operatorname{Tr}_B(\beta_Bx\smile\beta_By)
 =2m^2e_{\theta_B}(x,y).
\end{equation}
The common sign has squared to one; the factor two comes from the two
ordered terms. Injectivity of the rational first Chern class on $\NS(A)$
proves \eqref{eq:miniversal-divisor}, as an equality of N\'eron--Severi
classes rather than chosen line bundles.

The curve projector retains exactly the $(1,3)$ component after pullback
to $C\times B$. Every divisor has only external cohomological components,
because $H^1(B)=0$. They annihilate this mixed cycle by $H^3(C)=0$ and
$H^5(B)=0$, proving numerical primitivity. The remaining $(2,2)$ component
of the pulled-back family has zero square and zero product with the
$(1,3)$ component. Projection formula and
\eqref{eq:miniversal-divisor} give \eqref{eq:miniversal-curve-square}.
\end{proof}

\begin{theorem}[The complete prescribed curve-product form]
\label{bridge:prescribed-form}
Every ample numerical divisor on $C\times B$ is $H=at+h$, with $a>0$ and
$h$ ample on $B$. There is an orthogonal decomposition
\begin{equation}\label{eq:full-primitive-curve-form}
 P_H^2(C\times B)=(t-h/a)P_h^1(B)\ \perp\ M(C,B),
 \qquad P_h^1(B)=\{d:\deg_B(h^2d)=0\}.
\end{equation}
The first summand is positive definite, with pairing $-2\deg_B(hde)/a$.
Under \eqref{eq:mixed-hom-identification}, the entire second summand has
quadratic form
\begin{equation}\label{eq:prescribed-mixed-quadratic}
 q_{\theta_B,C}(F)=2\deg_C(Fa_C)^*\theta_B.
\end{equation}
This form is nondegenerate independently of its possible signs.
\end{theorem}
\begin{proof}
The reduced Picard variety of $B$ is zero, so there are no mixed numerical
divisor classes on $C\times B$. Restriction to the factors describes the
ample classes. Proposition~\ref{bridge:chow-comparison} gives
\begin{equation}\label{disp:prescribed-pairing:03}
 N^2(C\times B)=N^2(B)\oplus tN^1(B)\oplus M(C,B).
\end{equation}
The mixed part is orthogonal to the external parts and is annihilated by
$H$, by its bidegree $(1,3)$. For $x\in N^2(B)$ and $d\in N^1(B)$, the
external components of $H(x+td)$ vanish exactly when $ax+hd=0$ and
$\deg_B(hx)=0$. These conditions give
\eqref{eq:full-primitive-curve-form}. Its external pairing follows from
$t^2=0$ and is positive definite by the divisor index theorem.

Every mixed class is represented numerically by $z_{Fa_C}/m$, so
Lemma~\ref{bridge:normalization} proves
\eqref{eq:prescribed-mixed-quadratic}. For rational homomorphisms clear
denominators and divide the degree by their square; the theorem of the
square makes this independent of the choice.

Choose an auxiliary ample class $L$ on $A$ and put
$T=\phi_L^{-1}\phi_{\theta_B}\in\operatorname{End}^0(A)$.
It is invertible and Rosati self-adjoint. The polarization of
$q_{L,C}(F)=2\deg(Fa_C)^*L$ is a positive definite rational form
$\langle F,G\rangle_L$, since a nonzero $F$ is nonconstant on the Abel
curve. The line-bundle-to-homomorphism construction and the theorem of the
square give
\begin{equation}\label{disp:prescribed-pairing:04}
 q_{\theta_B,C}(F,G)=\langle TF,G\rangle_L
                     =\langle F,TG\rangle_L.
\end{equation}
Thus $q_{\theta_B,C}(F,TF)=\langle TF,TF\rangle_L>0$ for $F\ne0$.
This detects the zero vector without assigning a sign to $\theta_B$.
\end{proof}

\begin{corollary}\label{bridge:theta-criterion}
The class $\theta_B$ is ample if and only if the full numerical primitive
form of $C\times B$ is positive definite for every smooth projective
connected $C$ and every ample $H$. In the converse direction it suffices
to know nonnegativity of $q_{\theta_B,C}$ for every $C$.
\end{corollary}
\begin{proof}
If $\theta_B$ is ample, every nonzero rational homomorphism has positive
degree in \eqref{eq:prescribed-mixed-quadratic}. A rational symmetric form
positive on nonzero rational vectors is positive definite: a negative
real vector can be approximated rationally, while a singular rational
matrix has a rational kernel. Apply Theorem~\ref{bridge:prescribed-form}.

Conversely translate any $f:C\to A$ to be pointed. Nonnegativity in
\eqref{eq:prescribed-mixed-quadratic} implies nonnegative degree on every
integral curve of $A$, by normalization, so $\theta_B$ is nef. Since its
associated homomorphism is an isogeny, the nondegenerate nef criterion for
abelian varieties makes it ample: a positive multiple is numerically
equivalent to an effective divisor, whose kernel is still finite;
an effective nondegenerate class is ample
\cite[proof of Lemma~2.2]{BiswasHanumanthu}. The zero-dimensional
case is included by the empty-space convention.
\end{proof}

\section{The positive part of a surface fibration}
\label{sec:positive-fibration}

Let $k$ be algebraically closed of characteristic $p>0$, and let
\begin{equation}\label{disp:positive-fibration:01}
 b:B\longrightarrow P=\mathbf P^1_k
\end{equation}
be a surjective morphism from a smooth projective integral threefold.
Write $K=k(P)$ and $S=B_K$.  Throughout the construction of the positive
part, $S$ is smooth and geometrically integral, and
\begin{equation}\label{pos:generic-h1}
 H^1(S_{\bar K},\mathbf Q_\ell)=0\qquad(\ell\ne p).
\end{equation}
No condition on the closed fibres is imposed.  In particular, their
scheme-theoretic multiplicities need not be one.  The universal
zero-cycle hypothesis on the geometric generic surface will enter only
in Theorem~\ref{pos:geometric-sign}.

For a pointed smooth projective connected curve $(C,o)$, let
$\pi_C^1=\Delta_C-[o]\times C-C\times[o]$ and put
\begin{equation}\label{disp:positive-fibration:02}
 M_C=(\pi_C^1\otimes\Delta_B)_*N^2(C\times B),\qquad
 q_C(z,w)=\deg_{C\times B}(zw).
\end{equation}
The numerical form on $M_C$ is nondegenerate.  Indeed the curve
projectors give the orthogonal decomposition
\begin{equation}\label{pos:mixed-nondegenerate}
 N^2(C\times B)=
 \bigl(N^2(B)\oplus[o]N^1(B)\bigr)\perp M_C.
\end{equation}
The external block has zero diagonal blocks and the perfect numerical
pairing $N^2(B)\times N^1(B)\to\mathbf Q$ as its off-diagonal block.
Alternatively, the projector defining $M_C$ is self-transpose and
idempotent on the nondegenerate middle numerical form.  Every class in
$M_C$ has an actual rational Chow representative fixed by $\pi_C^1$.
Such a representative has cohomology in $H^1(C)\otimes H^3(B)$.

\subsection{Divisors of the generic surface and the horizontal image}

Condition~\eqref{pos:generic-h1} implies
$\operatorname{Pic}^0(S_{\bar K})_{\mathrm{red}}=0$.  Consequently
\begin{equation}\label{disp:positive-fibration:03}
 D=\Pic(S_{\bar K})_{\mathbf Q}
   =\operatorname{NS}(S_{\bar K})_{\mathbf Q}
\end{equation}
is finite dimensional.  Choose an ample divisor $h$ on $B$ and set
$d_0=h|_S$.  The surface divisor index theorem gives
\begin{equation}\label{pos:generic-divisor-split}
 D=\mathbf Qd_0\perp D_0,
 \qquad D_0=d_0^\perp,
 \qquad b_S|_{D_0}<0,
\end{equation}
where $b_S$ is intersection on $S_{\bar K}$.

There is a finite Galois extension $L/K$, of degree $d$ and group $G$,
over which a rational basis $d_1,\ldots,d_r$ of $D_0$ is represented by
divisors.  The same basis, together with $d_0$, spans the rational Picard
group after every further field extension of $L$.  Here a purely
inseparable field of definition causes no difficulty: push its divisor
down to the separable field of definition and divide by the inseparable
degree.  Geometric pullback recovers the original rational divisor
class with its full multiplicity.  After adjoining the finitely many
separable fields of definition and taking a Galois closure, all the
classes are defined.  Geometric N\'eron--Severi groups are unchanged by
extension of algebraically closed fields, while a geometrically trivial
line bundle becomes zero in the rational Picard group by descent and
the norm.  These facts prove the assertion for every extension, not
only for the chosen algebraic closure.

Let $q:T\to P$ be the normalization in $L$.  Thus $T$ is a smooth
projective curve and $q$ is finite flat.  Spread each $d_i$, for $i>0$,
as a cycle
\begin{equation}\label{disp:positive-fibration:04}
 Z_i\in\CH^2(T\times B)_{\mathbf Q},
 \qquad |Z_i|\subset T\times_P B,
\end{equation}
by closure of the divisor on the generic surface.  For the ample
direction use
\begin{equation}\label{disp:positive-fibration:05}
 Z_0=[T\times_P B]\cdot p_B^*h.
\end{equation}
Let $U_C$ be the space of numerical divisor classes on $C\times T$
fixed by $\pi_C^1$ on the first factor and by $\pi_T^1$ on the second.
Its intersection form $b_{C,T}$ is negative definite: these divisors
are orthogonal to a product ample divisor on the smooth surface
$C\times T$.  The image of $\pi_C^1\CH^1(C\times T)_{\mathbf Q}$ in
numerical divisors is precisely $U_C$; its additional pullbacks from
$\Pic^0(C)$ are numerically trivial.

For actual divisors $A_i$ representing classes in $U_C$, define
\begin{equation}\label{pos:horizontal-map}
 \Psi\left(\sum_{i=1}^r[A_i]\otimes d_i\right)
   =\frac1d\sum_{i=1}^r(Z_i)_*A_i\in M_C,
 \qquad H_C=\operatorname{im}\Psi.
\end{equation}
The correspondence action means
$(Z_i)_*A_i=(p_{CB})_*(p_{CT}^*A_i\cdot p_{TB}^*Z_i)$.
Changing a spread of a fixed generic divisor class changes $Z_i$ by
cycles of the form $[t]\times E$, with $E$ a surface on $B$.
Composition with such a cycle gives a product of a degree-zero divisor
on $C$ with $E$, which is numerically zero.  Numerical changes of $A_i$
also disappear, by adjunction.  This proves that \eqref{pos:horizontal-map}
is well defined on the indicated numerical tensor product.
The morphism $b$ is flat, since it is dominant from an integral variety
to a nonsingular curve.  By flat base change and the projection formula,
the $d_0$ term may be included without changing $H_C$: it is $h$ times
the pullback from $C\times P$ of $(1_C\times q)_*A_0$, whose mixed
cohomology vanishes because $H^1(P)=0$.

Let $V_C\subset M_C$ denote the subspace represented by actual mixed
cycles supported on finitely many fibres of $b$.

\begin{proposition}[The horizontal form]\label{pos:horizontal-positive}
Put
\begin{equation}\label{disp:positive-fibration:06}
 P_G=\frac1d\sum_{g\in G}(1_C\times g)^*\otimes g^*
 \quad\text{on }U_C\otimes D_0.
\end{equation}
Then $\Psi=\Psi P_G$, and $\Psi$ identifies $(U_C\otimes D_0)^G$
with $H_C$.  Under this identification the form on $H_C$ is
\begin{equation}\label{pos:horizontal-form}
 q_C(\Psi x,\Psi y)
 =\frac1d(b_{C,T}\otimes b_S)(P_Gx,P_Gy).
\end{equation}
In particular $H_C$ is positive definite and $H_C\perp V_C$.
\end{proposition}

\begin{proof}
In $\CH^1(T\times T)_{\mathbf Q}$ one has
\begin{equation}\label{pos:graph-composition}
 {}^tZ_j\circ Z_i
  =\sum_{g\in G}b_S(d_i,g^*d_j)[\Gamma_g],
 \qquad\Gamma_g=\{(t,gt):t\in T\}.
\end{equation}
The composition is supported on $T\times_P T$, whose one-dimensional
components are the graphs displayed here.  On an open set where $q$
is \`etale, $b$ is smooth, and the generic divisors spread as relative
Cartier divisors, the two incidence conditions intersect regularly.
The coefficient of $\Gamma_g$ is the intersection degree of $d_i$ and
$g^*d_j$ on their common smooth surface.  This remains true for
self-intersections by the Cartier self-intersection formula.
The omitted fibres have zero-dimensional image in $T\times T$ and
cannot contribute a divisor.  Thus \eqref{pos:graph-composition} is an
actual divisor correspondence identity.

Simultaneous pullback of $A_i$ and its generic divisor, followed by
change of variable on $T$, leaves the numerical class
\eqref{pos:horizontal-map} unchanged.  The possible differences of
closures have already been shown numerically trivial.  Hence
$\Psi=\Psi P_G$.  The pullbacks give an action of the opposite group;
their average is still a self-adjoint idempotent for
$b_{C,T}\otimes b_S$.  Applying correspondence adjunction to
\eqref{pos:graph-composition} gives
\begin{equation}\label{disp:positive-fibration:07}
 q_C(\Psi x,\Psi x)
 =\frac1{d^2}\sum_{g\in G}\sum_{i,j}
 b_{C,T}([A_i],(1_C\times g)^*[A_j])
 b_S(d_i,g^*d_j)
 =\frac1d(b_{C,T}\otimes b_S)(P_Gx,P_Gx).
\end{equation}
Polarization gives \eqref{pos:horizontal-form}.  The tensor product of
the two negative definite forms is positive definite.  Therefore
$\Psi$ is injective on the invariant subspace, and the asserted
identification follows from $\Psi=\Psi P_G$.

If $R$ is mixed and vertical, ${}^tZ_i\circ R$ is a divisor class on
$C\times T$ represented with support on $C\times q^{-1}(F)$ for a
finite set $F\subset P(k)$.  It is a linear combination of fibres over
points of $T$, and pairs to zero with $A_i$.  Adjunction proves
$H_C\perp V_C$.  All products with prescribed support can be formed
by refined diagonal pullback; transversality of the originally chosen
cycle representatives is not required.
\end{proof}

\subsection{Vertical squares with the actual multiplicities}

\begin{proposition}[Vertical intersection formula]\label{pos:vertical-squares}
Let $R$ be an actual mixed cycle on $C\times B$ supported on finitely
many fibres.  Choose a smooth projective alteration $u:B'\to B$, of
degree $e>0$, for which the reduced inverse image of these fibres is
a strict normal crossing divisor.  For each supporting point $t$ write
\begin{equation}\label{disp:positive-fibration:08}
 (bu)^*[t]=\sum_{i\in I_t}m_iE_i,\qquad
 R'=(1_C\times u)^*R
   =\sum_t\sum_{i\in I_t}(1_C\times i_i)_*D_i,
\end{equation}
where $i_i:E_i\hookrightarrow B'$ and
$D_i\in\pi_C^1\CH^1(C\times E_i)_{\mathbf Q}$.
Every component of each entire fibre occurs in $I_t$, even if its
coefficient $D_i$ is zero.  With $E_{ij}=E_i\cap E_j$, one has
\begin{equation}\label{pos:vertical-formula}
 \boxed{\displaystyle
 e\,q_C(R,R)=
 -\sum_t\sum_{\substack{i<j\\i,j\in I_t}}m_im_j
 \deg_{C\times E_{ij}}
 \left(\frac{D_i|_{ij}}{m_i}-\frac{D_j|_{ij}}{m_j}\right)^2
 \geq0.}
\end{equation}
The degree on a disconnected double curve means the sum over its
connected components.  Equality holds exactly when every displayed
difference is numerically trivial on every such product of curves.
\end{proposition}

\begin{proof}
De Jong's alteration theorem, applied to the threefold and the union
of the supporting fibres, supplies $u$ as stated
\cite[Theorem~4.1 and Remark~4.2]{deJong1996}.  Since the target is
proper, the open immersion in that theorem is proper and hence is
an isomorphism onto the projective compactification.  Regularity over
the perfect field $k$ gives smoothness.  No zero-cycle or first-cohomology
hypothesis on the geometric generic fibre of $B'$ is used.

Pullback between the smooth total spaces commutes with restriction
to the complement of the supporting fibres.  Localization therefore
expresses $R'$ as cycles on the components.  Applying $\pi_C^1$ gives
the indicated mixed divisor representatives.  The normal bundle
identity for the whole fibre is
\begin{equation}\label{disp:positive-fibration:09}
 m_i c_1(N_{E_i/B'})
   =-\sum_{j\ne i}m_j[E_{ij}]
   \quad\text{in }\Pic(E_i)_{\mathbf Q}.
\end{equation}
Indeed the line bundle pulled back from the point divisor on the base
restricts trivially to $E_i$.  The self-intersection term of
$(1_C\times i_i)_*D_i$ is $\deg D_i^2c_1(N_{E_i/B'})$.
The cross term for $i\ne j$ is
$\deg D_i|_{ij}D_j|_{ij}$.  Substituting the normal bundle identity
and collecting unordered pairs gives \eqref{pos:vertical-formula}
for $R'$.  Triple points introduce no additional term in this bilinear
square.  Distinct fibres have no cross terms.

Each divisor difference in \eqref{pos:vertical-formula} is mixed on a
product of two smooth curves, so its square is nonpositive by the
surface index theorem; equality is equivalent to numerical triviality
there.  The projection formula gives
$\deg(R')^2=e\deg R^2$, with the full degree of the alteration.
This proves the formula and its equality condition.
\end{proof}

Semidefiniteness is not enough to identify a positive subspace of
$M_C$: a subspace of a nondegenerate indefinite space can have a
nonzero radical.  The next two elementary cohomological lemmas account
for the equality case in \eqref{pos:vertical-formula}.

\begin{lemma}[Two facts for a normal crossing union]\label{pos:snc-cohomology}
Let $E=\bigcup_iE_i$ be a reduced strict normal crossing union of smooth
projective surfaces over $k$.
\begin{enumerate}
\item A tuple in $\bigoplus_iH^1(E_i,\mathbf Q_\ell)$ whose
restrictions agree on the double curves lifts to $H^1(E,\mathbf Q_\ell)$.
\item If $E$ lies in a smooth projective threefold $B'$, a class in
the image of $H^3(B',\mathbf Q_\ell)\to H^3(E,\mathbf Q_\ell)$ which
restricts to zero on every $E_i$ is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
The resolution by the closed strata is exact on geometric stalks:
at a point it is the augmented simplex on the branches through that
point.  It gives
\begin{equation}\label{pos:snc-spectral-sequence}
 E_1^{a,b}=\bigoplus_{i_0<\cdots<i_a}
 H^b(E_{i_0}\cap\cdots\cap E_{i_a},\mathbf Q_\ell)
 \Longrightarrow H^{a+b}(E,\mathbf Q_\ell).
\end{equation}
Over a finite field the terms in row $b$ are pure of weight $b$
by the Weil theorem for smooth projective varieties
\cite[(1.6)]{DeligneWeilI}.  The only possible further differential
from $E_2^{0,1}$ is $d_2:E_2^{0,1}\to E_2^{2,0}$; its source and
target have different weights, so it vanishes.  This proves (i).
The kernel of $H^3(E)\to\bigoplus_iH^3(E_i)$ has weights at most two
by \eqref{pos:snc-spectral-sequence}; the source $H^3(B')$ is pure of
weight three.  This proves (ii).

For an arbitrary algebraically closed $k$, spread the varieties,
all their closed strata, all inclusions, and $B'$ when present to a
connected smooth scheme of finite type over a finite field.  After
shrinking, the strata and the ambient variety are smooth and proper
over this base and form a relative normal crossing configuration.
Their higher direct images are lisse by smooth proper base change.
The relative version of \eqref{pos:snc-spectral-sequence} has lisse
terms; kernels, images, quotients, and the resulting extensions remain
lisse.  Its differential in (i) and the image--kernel intersection in
(ii) can therefore be checked at a closed point of the base.  The
finite-field weight argument applies there and proves the two
assertions at every geometric point.  This argument spreads the
geometric data and the maps, not an individual $\ell$-adic vector.
\end{proof}

\begin{lemma}[Weighted top-degree specialization]
\label{pos:weighted-top-specialization}
Let $g:B'\to T'$ be a surjective morphism from a smooth projective
integral threefold to a smooth projective curve, with connected fibres.
Suppose that $g^*[s]=\sum_i n_iE_i$ has strict normal crossing support.
Put $Y=C\times B'$, $f=g p_{B'}$, and $Y_i=C\times E_i$.
Fix a geometric generization from $s$ to the generic point of $T'$.
If $\alpha_s\in H^6(Y_s,\mathbf Q_\ell(3))$ maps to zero under the
generization of the stalks of $R^6f_*\mathbf Q_\ell(3)$, then
\begin{equation}\label{pos:weighted-specialization}
 \sum_i n_i\int_{Y_i}\alpha_s|_{Y_i}=0.
\end{equation}
\end{lemma}

\begin{proof}
The classes $[Y_i]$ are linearly independent in $H^2(Y,\mathbf Q_\ell(1))$.
To see this, choose an ample divisor $A$ on $Y$ and set
$a_{ij}=\deg A^2[Y_i][Y_j]$.  For $i\ne j$ these numbers are
nonnegative and are positive exactly when $E_i$ and $E_j$ meet.
The intersection graph is connected.  The matrix $a=(a_{ij})$ kills
$n=(n_i)$, since the full fibre restricts trivially to each component,
and
\begin{equation}\label{disp:positive-fibration:10}
 x^tax=-\sum_{i<j}a_{ij}n_in_j
       (x_i/n_i-x_j/n_j)^2.
\end{equation}
Its kernel over $\mathbf Q$ is the line $\mathbf Qn$, and the same
rank calculation applies over $\mathbf Q_\ell$.  A cohomological
relation between the $[Y_i]$ must consequently be a scalar multiple
of the full fibre.  Pairing with $A^3$ excludes a nonzero such multiple.

Poincar\'e duality on the smooth fourfold $Y$ now makes
\begin{equation}\label{disp:positive-fibration:11}
 H^6(Y,\mathbf Q_\ell(3))
   \longrightarrow\bigoplus_iH^6(Y_i,\mathbf Q_\ell(3))
\end{equation}
surjective.  The right side is $H^6(Y_s,\mathbf Q_\ell(3))$:
apply the strata resolution to $C\times\bigcup_iE_i$ and use the
dimensions of double and triple intersections.  Nilpotent thickening
does not affect these groups.  Thus $\alpha_s$ lifts to a global
class $\beta\in H^6(Y,\mathbf Q_\ell(3))$.

Functoriality of the generization map shows that $\beta$ restricts
to zero on the geometric generic fibre.  Its section of $R^6f_*$
therefore vanishes on a nonempty open over which that sheaf is lisse.
Choose $t$ in this open.  Then $\int_Y\beta f^*[t]=0$.  This assertion
uses no trace map for a singular fibre: alter each reduced component
to a smooth projective variety, evaluate the pulled-back zero class,
divide by the alteration degree, and include its fibre multiplicity.
Since $[s]=[t]$ in $H^2(T',\mathbf Q_\ell(1))$, evaluation against
$f^*[s]$ gives \eqref{pos:weighted-specialization}.
\end{proof}

\begin{proposition}[Strict positivity of the vertical image]
\label{pos:vertical-positive}
Under \eqref{pos:generic-h1}, the form on $V_C$ is positive definite.
More precisely, if a rational mixed vertical class satisfies
$q_C(R,R)=0$, then it is zero in $M_C$.
\end{proposition}

\begin{proof}
Use one alteration and the notation of
Proposition~\ref{pos:vertical-squares}.  Equality in
\eqref{pos:vertical-formula} says that the scaled divisor classes
$D_i/m_i$ and $D_j/m_j$ have equal restrictions in cohomology on
every double curve.  We use here only the classical equivalence of
numerical and rational homological equivalence for divisors.

Take the Stein factorization
\begin{equation}\label{disp:positive-fibration:12}
 B'\xrightarrow{g}T'\xrightarrow{\nu}P
\end{equation}
of $bu$.  The normal curve $T'$ is smooth, $\nu$ is finite, and
$g$ has connected fibres.  For $s\in\nu^{-1}(t)$ write
\begin{equation}\label{disp:positive-fibration:13}
 g^*[s]=\sum_{i\mid s}n_iE_i,
 \qquad m_i=e_s n_i,
\end{equation}
where $e_s$ is the order of $\nu^*[t]$ at $s$, including any
inseparable multiplicity.  By Lemma~\ref{pos:snc-cohomology}(i),
the compatible tuple of classes $\operatorname{cl}(D_i)/m_i$ lifts to
\begin{equation}\label{disp:positive-fibration:14}
 z_s\in H^1(C)\otimes
 H^1\left(\bigcup_{i\mid s}E_i\right)(1)
 \subset H^2(Y_s,\mathbf Q_\ell(1)).
\end{equation}

Let $W$ be any actual mixed cycle on $C\times B$, and put
$W'=(1_C\times u)^*W$.  Its cohomology restricts to zero on the
geometric generic fibre over $T'$.  Indeed it factors through
\begin{equation}\label{disp:positive-fibration:15}
 H^1(C)\otimes H^3(S_{\bar K})=0,
\end{equation}
by \eqref{pos:generic-h1} and duality for the \emph{original} smooth
surface $S_{\bar K}$.  No smoothness assertion for the altered
generic fibre is needed.  Cup products commute with the generization
maps.  Thus $\alpha_s=z_s\smile\operatorname{cl}(W')|_{Y_s}$
satisfies Lemma~\ref{pos:weighted-top-specialization}.
Multiplying its conclusion by $e_s$ gives
\begin{equation}\label{disp:positive-fibration:16}
 0=\sum_{i\mid s}m_i\int_{C\times E_i}
       \frac{\operatorname{cl}(D_i)}{m_i}
       \smile\operatorname{cl}(W')|_{C\times E_i}.
\end{equation}
Sum over $s$ and over the supporting points $t$.  The result is
\begin{equation}\label{disp:positive-fibration:17}
 0=\deg(R'W')=e\deg(RW).
\end{equation}
It holds for every mixed $W$.  Nondegeneracy of $M_C$, proved in
\eqref{pos:mixed-nondegenerate}, gives $R=0$ numerically.

The rational form on $V_C$ is positive semidefinite by
\eqref{pos:vertical-formula} and density.  A degenerate rational matrix
has a nonzero rational kernel vector.  The preceding argument excludes
one, so the real form is positive definite.  This conclusion concerns
numerical classes; it does not assert Chow triviality of the divisor
differences on the double curves.
\end{proof}

\begin{theorem}[The two positive subspaces]\label{pos:positive-blocks}
For every $C$, under \eqref{pos:generic-h1}, the horizontal and
vertical constructions give a positive definite orthogonal direct sum
\begin{equation}\label{disp:positive-fibration:18}
 H_C\perp V_C\subset M_C.
\end{equation}
Its horizontal form is \eqref{pos:horizontal-form}.  Its vertical
form is computed on any alteration as
\eqref{pos:vertical-formula}, divided by the alteration degree.
These constructions and equalities retain all fibre components and
their actual multiplicities, including in characteristic two and in
wild fibres.
\end{theorem}

\begin{proof}
Combine Propositions~\ref{pos:horizontal-positive},
\ref{pos:vertical-squares}, and \ref{pos:vertical-positive}.
Orthogonality and positive definiteness make the sum direct.
\end{proof}

\subsection{When the geometric generic zero-cycles are universal}

\begin{theorem}[The vanishing-remainder case]\label{pos:geometric-sign}
Suppose that the degree map on $\CH_0(S_{\bar K})_{\mathbf Q}$ is
an isomorphism after every extension of $\bar K$.  Then:
\begin{enumerate}
\item $B$ has universally trivial rational zero-cycles;
\item every actual mixed cycle on $C\times B$ is, in rational Chow,
the sum of a horizontal cycle and a vertical cycle, for every $C$;
in particular $M_C=H_C\perp V_C$ is positive definite;
\item for every ample numerical class $H$ on $C\times B$, the
complete numerical primitive middle form on $P_H^2(C\times B)$ is
positive definite;
\item the prescribed class $\theta_B$ is ample.  If, in addition,
$\CH_0(B)_{\mathbf Z[1/N]}$ is universally trivial for an integer
$N$ prime to $p$, then $\theta_B$ is a principal polarization.
\end{enumerate}
No section of $b$ and no regularity or reducedness of the closed
fibres is required.
\end{theorem}

\begin{proof}
First the degree map on $\CH_0(S_E)_{\mathbf Q}$ is an isomorphism
for every extension $E/K$.  For injectivity, pass to an algebraic
closure containing $\bar K$ and descend the finitely many rational
equivalences to a finite extension of $E$.  Restriction followed by
proper transfer multiplies by the full degree, which is invertible
over $\mathbf Q$, also for an inseparable extension.  A closed point,
divided by its degree, gives surjectivity.

Normalize the closure in $B$ of a closed point of $S$.  It gives a
smooth projective curve $T_0$, a morphism $r:T_0\to B$, and a finite
flat morphism $q_0=br:T_0\to P$ of degree $e_0>0$.  Let $\eta_B$
be the generic point of $B$ and write $t=b(\eta_B)\in P(k(B))$.
The preceding degree-map assertion on the surface over this point
gives
\begin{equation}\label{disp:positive-fibration:19}
 [\eta_B]=e_0^{-1}r_*q_0^*[t]
       \quad\text{in }\CH_0(B_{k(B)})_{\mathbf Q}.
\end{equation}
For any $s\in P(k)$, the points $t$ and $s$ are rationally equivalent
on $P_{k(B)}$.  Finite flat pullback and proper pushforward yield
\begin{equation}\label{disp:positive-fibration:20}
 [\eta_B]=\bigl(e_0^{-1}r_*q_0^*[s]\bigr)_{k(B)}.
\end{equation}
Localization spreads this equality to a rational decomposition of
the diagonal of $B$ with a constant degree-one term.  After any field
extension, move zero-cycles away from the proper support of the
remaining term.  The diagonal identity then proves the asserted
universal degree isomorphism for $B$.

The same diagonal argument for $S_{\bar K}$ gives
$\operatorname{Pic}^0(S_{\bar K})_{\mathrm{red}}=0$ and
\eqref{pos:generic-h1}.  We can therefore use the constructions
above.  Let $W=\pi_C^1W$ be an actual rational Chow cycle on
$C\times B$.  Restrict to $C_L\times S_L$, then to the generic
point of $C_L$.  Its zero-cycle there is equal in Chow to a multiple
of a fixed degree-one rational zero-cycle on $S_L$.  Subtract the
constant spread.  Localization along $C_L$ expresses the difference
as pushforwards of divisors on $S_{L(x)}$ for finitely many closed
points $x\in C_L$.  The split generic Picard basis and projection
formula express these as $[x]\boxtimes d_i$, including inseparable
residue-field degrees.  Applying $\pi_C^1$ now gives the actual equality
\begin{equation}\label{pos:all-cycle-generic-split}
 W_L=\sum_{i=0}^r a_i\boxtimes d_i,
 \qquad a_i\in\Pic^0(C_L)_{\mathbf Q}.
\end{equation}
Spread $a_i$ as a divisor $A_i$ on the smooth surface $C\times T$
and apply the curve projector.  Normalized transfer gives
\begin{equation}\label{disp:positive-fibration:21}
 W=H+R,\qquad
 H=\frac1d\sum_{i=0}^r(Z_i)_*A_i,
\end{equation}
where $R$ is supported on finitely many fibres of $b$, by localization
over $P$.  Both terms are actual mixed Chow classes.  The $d_0$ term
is numerically zero, as shown above.  Theorem~\ref{pos:positive-blocks}
proves (ii).

The universal zero-cycle condition gives $H^1(B)=H^5(B)=0$.
Thus all numerical divisors on $C\times B$ are external and every
ample class has the form $H=h_1+a[o]$, with $h_1$ ample and $a>0$.
The complete primitive decomposition of
Theorem~\ref{bridge:prescribed-form} is
\begin{equation}\label{disp:positive-fibration:22}
 P_H^2(C\times B)
 =\bigl([o]-a^{-1}h_1\bigr)
       \{d'\in N^1(B):\deg(h_1^2d')=0\}
   \perp M_C.
\end{equation}
The external block has square $-2a^{-1}\deg(h_1(d')^2)$, strictly
positive away from zero by the divisor index theorem on $B$.
The mixed block is positive by (ii).  This proves (iii), also for
real ample numerical classes.

Finally, for a normalized miniversal cycle of degree $m$ and every
morphism $f:C\to\operatorname{Ab}^2(B)$, the fixed comparison
of Lemma~\ref{bridge:normalization} gives
\begin{equation}\label{disp:positive-fibration:23}
 2m^2\deg_Cf^*\theta_B=\deg_{C\times B}z_f^2\geq0.
\end{equation}
Hence the prescribed $\theta_B$ is nef.  Its associated homomorphism
is an isogeny, so it is ample; this is the criterion of
Corollary~\ref{bridge:theta-criterion}.  Under the additional
$\mathbf Z[1/N]$ hypothesis with $p\nmid N$, the associated
homomorphism is an isomorphism by
\cite[Theorem~12.12(2)]{ACMV2025}, and the polarization is principal.
The rational zero-cycle hypothesis alone does not supply that
prime-to-characteristic strengthening.
\end{proof}

\begin{remark}\label{pos:sign-scope}
The geometric sign calculation uses divisor index theorems, the
actual incidence correspondences, proper alteration, and the
equality analysis above.  It uses neither a divisor Tate theorem nor
a general codimension-two sign conjecture.  The final passage to
$\theta_B$ uses its already established, signed Bloch normalization;
an auxiliary ample class on an unrelated abelian variety would not
replace that comparison.  The theorem gives a range in which the
Chow remainder vanishes.  It does not assert that an arbitrary
threefold with universally trivial rational zero-cycles admits a
fibration whose geometric generic surface satisfies its stronger
zero-cycle hypothesis.
\end{remark}

\section{The actual Chow remainder}
\label{sec:chow-remainder}

Let $X$ be a smooth projective integral threefold over an algebraically
closed field $k$ of characteristic $p>0$, with universally trivial
rational zero-cycles.  Let
\begin{equation}\label{disp:chow-remainder:01}
 b:X\longrightarrow P=\mathbb P^1_k,\qquad K=k(P),\qquad S=X_K
\end{equation}
be a dominant morphism with smooth geometrically integral generic fibre,
and assume
\begin{equation}\label{rem:h1-assumption}
 H^1(S_{\overline K},\mathbb Q_\ell)=0,\qquad \ell\ne p.
\end{equation}
We do not assume universal triviality of the Chow group of the geometric
generic surface.  Put $A_X=\operatorname{Ab}^2(X)$ and retain the
prescribed nondegenerate class $\theta_X$.  For a pointed smooth
projective connected curve $(C,o)$ write
\begin{equation}\label{disp:chow-remainder:02}
 M_C=\Pi_1^C N^2(C\times X),\qquad q_C(z,w)=\deg_{C\times X}(zw).
\end{equation}
Proposition~\ref{bridge:chow-comparison} and Theorem~\ref{bridge:prescribed-form}
identify $M_C$ with $\operatorname{Hom}^0(J(C),A_X)$ and give
\begin{equation}\label{rem:prescribed-form}
 q_C(F,F)=2\deg_C(Fa_C)^*\theta_X.
\end{equation}
In particular this form is nondegenerate before its sign is decided.
All Chow groups below have rational coefficients.

\subsection{Successive restriction and the complete quotient}

Define
\begin{equation}\label{rem:actual-quotient}
 \mathcal R_C(S/K)=
 \frac{\mathrm{CH}_0(S_{K(C)})_{\mathbb Q}}
 {\operatorname{im}\bigl(\mathrm{CH}_0(S)_{\mathbb Q}
             \longrightarrow\mathrm{CH}_0(S_{K(C)})_{\mathbb Q}\bigr)}.
\end{equation}
The denominator contains all zero-cycles defined over $K$, not only a
chosen degree-one class.  Specialization at the $K$-rational point
$o\in C_K$ splits the constant-field map.  Thus the quotient may also
be identified with the kernel of that specialization.  It is an
actual Chow quotient.

Recall the horizontal and vertical spaces of the preceding section.
Choose $d_0=h|_S$ for an ample $h$ on $X$ and a basis $d_1,\ldots,d_r$
of $d_0^\perp$ in $\operatorname{Pic}(S_{\overline K})_{\mathbb Q}$.
The reduced Picard variety is zero by \eqref{rem:h1-assumption}.
After a finite Galois extension $L/K$ this rational Picard group is
split.  Purely inseparable fields of definition can first be removed
by proper pushforward and division by their full degree.  Let
$T\to P$ be the normalization in $L$.  Closing the $d_i$ on the
incidence $T\times_P X$ gives
$Z_i\in\mathrm{CH}^2(T\times X)_{\mathbb Q}$; for $i=0$ use the
pullback of $h$ on that incidence.  The horizontal space $H_C$ is the
sum of the images
\begin{equation}\label{disp:chow-remainder:03}
 (Z_i)_*\bigl(\Pi_1^C\mathrm{CH}^1(C\times T)_{\mathbb Q}\bigr)
 \subset M_C.
\end{equation}
The vertical space $V_C$ is the image of mixed cycles supported on
finitely many fibres of $b$.

\begin{theorem}[The Chow restriction sequence]\label{rem:chow-sequence}
Successive generic restriction induces an exact sequence
\begin{equation}\label{rem:exact-sequence}
 0\longrightarrow H_C\mathbin{\perp}V_C\longrightarrow M_C
 \xrightarrow{\ r_C\ }\mathcal R_C(S/K)\longrightarrow0.
\end{equation}
Both spaces in the kernel have positive definite forms.  The map
$r_C$ is independent of the actual mixed Chow representative.  The
natural map from \eqref{rem:actual-quotient} to the analogous quotient
after an algebraic extension of $K$ is injective.
\end{theorem}

\begin{proof}
The full Chow kernel in Proposition~\ref{bridge:chow-comparison} consists
of $\operatorname{Pic}^0(C)(k)_{\mathbb Q}\boxtimes N^1(X)$.
Such products are supported over finitely many points of $C$ and
restrict to zero at its generic point.  Hence successive restriction
factors through $M_C$.

Close a zero-cycle over $K(C)$ first over $C_K\times S$ and then over
$C\times X$, obtaining $Z$.  The curve projector gives
\begin{equation}\label{rem:mixed-normalization}
 \Pi_1^C Z=Z-p_X^*Z_o-[o]\boxtimes(p_X)_*Z.
\end{equation}
The second term becomes a constant zero-cycle and the third disappears
at the generic point of $C$.  This proves surjectivity.  Refined
restriction to $o$ is independent of the closure: a supported
correction at $o$ has trivial normal line, and corrections at other
points are disjoint from $o$.  This also describes the specialization
following \eqref{rem:actual-quotient}.

Both $H_C$ and $V_C$ lie in the kernel.  The vertical assertion is
immediate upon restriction to $S$.  A horizontal term restricts to a
transfer of a divisor on $C_L$ times $d_i$ and vanishes at the generic
point of $C_L$.

Conversely, let an actual mixed $W$ have zero image in the quotient.
Subtract a constant cycle on $C_K\times S$ so that its restriction at
the generic point of $C_K$ is zero in Chow.  Over $L$, localization
along $C_L$ expresses the difference using pushforwards of divisors on
$S_{L(x)}$ for finitely many closed points $x\in C_L$.  The split
$d_i$ generate the rational Picard group after every further
extension: its reduced Picard variety is zero and its geometric
rational N\'eron--Severi group is already split.  Projection formula,
including inseparable residue degrees, expresses the supported terms
by $[x]\boxtimes d_i$.  Applying $\Pi_1^C$ again gives an equality
\begin{equation}\label{rem:localization-equality}
 W|_{C_L\times S_L}=\sum_{i=0}^r a_i\boxtimes d_i,
 \qquad a_i\in\operatorname{Pic}^0(C_L)_{\mathbb Q}.
\end{equation}
Spread $a_i$ to a divisor on $C\times T$ and apply the curve projector.
Normalized transfer yields a horizontal class agreeing with $W$ over
$K$.  Localization over $P$ leaves a mixed vertical class.  The kernel
is therefore $H_C+V_C$.  Its orthogonality and strict positivity follow
from Theorem~\ref{pos:positive-blocks}, so the sum is direct.

For a finite extension $K'/K$, restriction followed by transfer on
these quotients is multiplication by $[K':K]$.  Transfer takes
constants to constants, with the full inseparable degree included.
Rational coefficients give injectivity.  A rational equivalence over
an algebraic extension is defined over a finite subextension.
\end{proof}

\subsection{The positive abelian part and its prescribed complement}

Choose a nonempty $U\subset P$ on which $b$ is smooth and the splitting
cover is finite \textit{\'etale}.  Choose a smooth projective alteration
$u:X'\to X$ for which the inverse image of $X\setminus X_U$ has strict
normal crossing support $E=\bigcup E_i$.  Each horizontal family gives
a homomorphism $J(T)\to A_X$.  Each $E_i\to X$ gives a homomorphism
$\operatorname{Pic}^0(E_i)_{\mathrm{red}}\to A_X$ by its Poincar\'e
family and proper pushforward.  Let $A_g$ be the sum of these image
abelian subvarieties.

\begin{proposition}[A complement for the prescribed class]
\label{rem:abelian-complement}
For every $C$,
\begin{equation}\label{rem:geometric-abelian-image}
 H_C\oplus V_C=\operatorname{Hom}^0(J(C),A_g)
       \subset\operatorname{Hom}^0(J(C),A_X).
\end{equation}
The variety $A_g$ is independent of the spreading and alteration
choices, and $\theta_X|_{A_g}$ is ample.  Put
\begin{equation}\label{rem:ar-definition}
 A_r=\bigl(\ker(\iota_g^\vee\phi_{\theta_X})^0\bigr)_{\mathrm{red}},
 \qquad \iota_g:A_g\hookrightarrow A_X.
\end{equation}
Addition $A_g\times A_r\to A_X$ is an isogeny and pulls back
$\theta_X$ with zero cross term.  Its restriction to $A_r$ is
nondegenerate.  Restriction identifies
\begin{equation}\label{rem:remainder-hom}
 \mathcal R_C(S/K)\simeq(H_C\oplus V_C)^\perp
        \simeq\operatorname{Hom}^0(J(C),A_r),
\end{equation}
with quadratic form
\begin{equation}\label{rem:remainder-form}
 q_r(F)=2\deg_C(Fa_C)^*(\theta_X|_{A_r}).
\end{equation}
In particular the actual quotient is finite dimensional.  No sign on
\eqref{rem:remainder-form} is asserted.
\end{proposition}

\begin{proof}
On a smooth fibre in $U$, a mixed divisor has cohomology in
$H^1(C)\otimes H^1(S_t)=0$ and contributes zero to $M_C$.  On the
remaining fibres, pullback to $X'$ and pushforward divided by
$\deg u$ show that $V_C$ is the sum of the images of mixed divisors
on $C\times E_i$.  The Picard functor identifies their numerical
spaces with
$\operatorname{Hom}^0(J(C),\operatorname{Pic}^0(E_i)_{\mathrm{red}})$.
Similarly, a horizontal correspondence acts by composition with its
map $J(T)\to A_X$.  The surjection from the product of these source
abelian varieties to $A_g$ splits in the isogeny category by Poincar\'e
reducibility.  Applying $\operatorname{Hom}^0(J(C),-)$ proves
\eqref{rem:geometric-abelian-image}.

Intrinsically, $A_g$ is the sum of the images of all homomorphisms in
$\ker r_C$, as $C$ varies; every abelian variety is a quotient of a
Jacobian.  This gives independence of choices.  Equation
\eqref{rem:prescribed-form} and positivity of the kernel show that
$\theta_X|_{A_g}$ has positive degree on every nonconstant curve.
It is nef.  A positive dimensional reduced connected kernel of its
associated homomorphism would contain a curve of degree zero.
Its kernel is thus finite, and the nondegenerate nef criterion for
abelian varieties makes it ample.

It follows that $\iota_g^\vee\phi_{\theta_X}\iota_g$ is an isogeny.
Thus $A_g\cap A_r$ is finite and their dimensions add to $\dim A_X$.
This proves the addition assertion.  Definition
\eqref{rem:ar-definition} gives the zero cross term; nondegeneracy
on $A_r$ follows from that on $A_X$ and $A_g$.  The polarized mixed
comparison identifies the summands with the orthogonal Hom spaces.
Finally, the kernel of \eqref{rem:exact-sequence} is nondegenerate,
so its orthogonal complement maps isomorphically to the actual
quotient, with the stated form.
\end{proof}

The pairing on $\mathcal R_C(S/K)$ is defined by its unique orthogonal
lift in $M_C$.  We are not assigning a self-intersection to a
zero-cycle on $S$.  The exact Chow kernel makes actual restriction
well defined; the nondegenerate positive kernel supplies this lift.

\subsection{Restriction to the altered boundary}

\begin{lemma}[Boundary vanishing]\label{rem:boundary-vanishing}
Let $W\in M_C$ be orthogonal to $V_C$.  For an actual mixed
representative put $W'=(1_C\times u)^*W$.  Then
\begin{equation}\label{rem:boundary-zero}
 \operatorname{cl}(W')|_{C\times E}=0.
\end{equation}
\end{lemma}

\begin{proof}
Write $W_i=W'|_{C\times E_i}$.  Projection formula says that it pairs
to zero with every actual mixed divisor on $C\times E_i$.  For an
Albanese map $a_i:E_i\to J_i$ choose an auxiliary ample line bundle
$L_i$ on $J_i$ and form
\begin{equation}\label{disp:chow-remainder:04}
 \Lambda_i=(a_i\times a_i)^*
       (m^*L_i-p_1^*L_i-p_2^*L_i)
       \in\mathrm{CH}^1(E_i\times E_i)_{\mathbb Q}.
\end{equation}
Its K\"unneth tensor is the nonsingular polarization tensor, and
$a_i^*$ identifies first cohomology.  Poincar\'e duality thus makes
its action an isomorphism $H^3(E_i)\to H^1(E_i)(-1)$, also when
these groups are zero.  Set $D=(\Lambda_i)_*W_i$, an actual mixed
divisor.  For a product ample $H$ on $C\times E_i$, adjunction gives
\begin{equation}\label{disp:chow-remainder:05}
 \deg(D^2H)=\deg\bigl(W_i\,({}^t\Lambda_i)_*(DH)\bigr)=0.
\end{equation}
Only the mixed component of the test is relevant.  Also
$\deg(DH^2)=0$ by its K\"unneth degree.  The divisor index theorem
and the divisor equivalence theorem make $D$ cohomologically zero.
The preceding isomorphism gives $\operatorname{cl}(W_i)=0$.

The $X'$-factor of $\operatorname{cl}(W')$ has degree three.
Lemma~\ref{pos:snc-cohomology}(ii) says that the restriction of a
global degree-three class to $E$ which vanishes on every component
vanishes on their union.  Tensoring with $H^1(C)$ proves the claim.
\end{proof}

The auxiliary polarization in this argument detects a zero class.
It does not supply a positive sign to the prescribed class on $A_r$.

\subsection{The entire interior-cohomology realization}

On the smooth open put
\begin{equation}\label{disp:chow-remainder:06}
 \mathcal L=R^2b_{U*}\mathbb Q_\ell,\qquad
 \mathcal D=\langle\text{geometric generic divisor classes}\rangle,
 \qquad \mathcal T=\mathcal D^\perp.
\end{equation}
After shrinking $U$, these are local systems and
$\mathcal L=\mathcal D\perp\mathcal T$.  The divisor index theorem
gives nondegeneracy on $\mathcal D$, and a finite \textit{\'etale}
cover splits it.  Define
\begin{equation}\label{disp:chow-remainder:07}
 H^1_!(U,\mathcal T)=
 \operatorname{im}\bigl(H^1_c(U,\mathcal T)
                       \longrightarrow H^1(U,\mathcal T)\bigr).
\end{equation}

\begin{theorem}[Full realization of the remainder]
\label{rem:full-realization}
The Bloch comparison and restriction to $X_U$ induce an isomorphism
\begin{equation}\label{rem:parabolic-realization}
 V_\ell A_r\ \simeq\ H^1_!(U,\mathcal T)(2).
\end{equation}
In the prescribed convention for $\theta_X$, its alternating form
is the negative of the cup pairing on the right, computed using one
compactly supported lift and the surface intersection form.
If $H^1_!(U,\mathcal T)=0$, every quotient
\eqref{rem:actual-quotient} vanishes and $\theta_X$ is ample.  This
sufficient condition holds when $\mathcal T=0$, and also when
$\mathcal T$ is constant on $U$.
\end{theorem}

\begin{proof}
Temporarily suppress twists, and let $B_g,B_r\subset H^3(X)$ be the
images of $V_\ell A_g,V_\ell A_r$ under the Bloch isomorphism.
Proposition~\ref{rem:abelian-complement} gives a nonsingular
orthogonal sum $H^3(X)=B_g\perp B_r$.

The only term of total degree three in Leray for $b_U$ is $(1,2)$:
$R^1$ and $R^3$ vanish by \eqref{rem:h1-assumption} and duality,
and the base has cohomological dimension at most two.  No incoming
or outgoing differential remains.  The same argument with compact
supports applies because $b_U$ is proper.  Thus
\begin{equation}\label{rem:leray-identifications}
 H^3(X_U)=H^1(U,\mathcal L),\qquad
 H^3_c(X_U)=H^1_c(U,\mathcal L),
\end{equation}
compatibly with forgetting supports.

We first separate the coefficient systems.  Choose a surjection
$J(C)\to A_r$ and an actual mixed representative $W$ of its composite
with $A_r\to A_X$; take $W=0$ if $A_r=0$.  Orthogonality to $H_C$
says that the mixed divisor ${}^tZ_i\circ W$ on $C\times T$ pairs
to zero with all mixed divisors.  The divisor index theorem makes its
cohomology zero.  On the smooth cover $U_T\to U$, the action of
${}^tZ_i$ in \eqref{rem:leray-identifications} is pullback followed
by contraction with $d_i$ for the surface intersection pairing.
This follows from the incidence, relative cup product and projection
formula.  A higher-base-filtration term of the spread contributes
zero to this degree-one output.  The $d_i$ have nonsingular divisor
matrix, and finite \textit{\'etale} pullback is injective by trace.
Consequently
\begin{equation}\label{rem:coefficient-separation}
 B_r|_{X_U}\subset H^1(U,\mathcal T),\qquad
 B_g|_{X_U}\subset H^1(U,\mathcal D).
\end{equation}
For the second inclusion use the actual generators of $A_g$:
vertical terms disappear on $U$, and horizontal terms are cup
products with relative divisors after the finite cover, followed by
transfer.  Their coefficients lie in $\mathcal D$.

Apply Lemma~\ref{rem:boundary-vanishing} to a generating $W$ and
contract its curve factor.  It gives $u^*B_r|_E=0$.  Localization
for $X'_U\subset X'$ yields
\begin{equation}\label{disp:chow-remainder:08}
 u^*B_r\subset
 \operatorname{im}\bigl(H^3_c(X'_U)\longrightarrow H^3(X')\bigr).
\end{equation}
Proper pushforward divided by $\deg u$ therefore gives
\begin{equation}\label{rem:compact-image}
 B_r\subset
 \operatorname{im}\bigl(H^3_c(X_U)\longrightarrow H^3(X)\bigr).
\end{equation}
Compatibility with extension by zero is dual to compatibility of
ordinary restriction with pullback between the smooth spaces.
Projection formula gives $u_*u^*=(\deg u)\operatorname{id}$.
Here $X'_U\to U$ need not be smooth, and no tame alteration is used.

If $v\in B_r$ restricts to zero on $X_U$, it pairs to zero with
$B_r$ by \eqref{rem:compact-image}.  Nondegeneracy forces $v=0$.
Equations \eqref{rem:leray-identifications}--\eqref{rem:compact-image}
give an injection $B_r\to H^1_!(U,\mathcal T)$.
For surjectivity take a compactly supported lift of any class in
$H^1_!(U,\mathcal T)$, view it in $H^3_c(X_U)$, and extend it to
$H^3(X)$.  Split this global class in $B_g\perp B_r$ and restrict
back to $X_U$.  The complementary systems in
\eqref{rem:coefficient-separation} force the $B_r$ component to
restrict to the original class.  This proves the assertion for the
entire interior cohomology, not only a selected algebraic image.

Cup product and trace respect Leray.  The top term is $(2,4)$,
and moving a fibre factor of degree two past a base factor of degree
one contributes sign $+1$.  A compactly supported lift for one
argument therefore computes the global cup pairing.  Its choice
does not change the value by adjunction.  Restoring the twist and
the negative sign of the prescribed Bloch convention proves the
pairing assertion.

If the right side of \eqref{rem:parabolic-realization} vanishes,
then $A_r=0$.  Proposition~\ref{rem:abelian-complement} proves
ampleness and vanishing of every actual quotient.  For a constant
coefficient system, the image $H^1_c(U)\to H^1(U)$ factors through
$H^1(P)=0$, giving the last sufficient condition.
\end{proof}

The function-field quotient in \eqref{rem:actual-quotient} belongs
to the established approach to the Albanese kernel of a surface;
see Kahn~\cite[\S3.1]{KahnAlbanese}.  The statements here compare
that actual quotient with the prescribed abelian complement and
its full interior-cohomology realization under the assumptions on
the total threefold.  An abelian variety underlying the remainder,
or an unrelated ample class on it, gives no sign for
\eqref{rem:remainder-form}.

\section{High pencils retain the original pairing in the remainder}
\label{sec:pencil-boundary}

The vanishing criterion in Theorem~\ref{rem:full-realization} has a
precise limitation.  On general high pencils the positive horizontal
and vertical spaces can both vanish, while the entire original mixed
form survives in the actual Chow quotient.

\begin{theorem}[The full remainder of a general high pencil]
\label{pen:main}
Let $B$ be a smooth projective integral threefold over an algebraically
closed field $k$ of characteristic $p>0$, with universally trivial
rational zero-cycles.  Let $H$ be very ample and let $m\ge4$.
There is a nonempty Zariski open subset of the Grassmannian of pencils
in $|mH|$ with the following property.  A pencil in this open has
smooth connected base curve $D$; its blowup
\begin{equation}\label{disp:pencil-boundary:01}
 v:X=\operatorname{Bl}_D B\longrightarrow B,
 \qquad b:X\longrightarrow\mathbb P^1
\end{equation}
has smooth geometrically integral generic surface $S/K$, and
\begin{equation}\label{pen:picard-equality}
 \operatorname{Pic}(S_{\overline K})_{\mathbb Q}
 =\operatorname{im}\bigl(\operatorname{Pic}(B)_{\mathbb Q}
                \longrightarrow\operatorname{Pic}(S_{\overline K})_{\mathbb Q}\bigr).
\end{equation}
For this single pencil, $H_C=V_C=0$ for every pointed smooth projective
curve $C$.  Consequently actual restriction gives
\begin{equation}\label{pen:full-remainder}
 \mathcal R_C(S/K)\simeq
 \operatorname{Hom}^0(J(C),A_B)
 \mathbin{\perp}\operatorname{Hom}^0(J(C),J(D)).
\end{equation}
The first summand carries exactly the prescribed mixed form of $B$.
The second is positive definite, with the form equal to the negative
of the mixed divisor intersection form on $C\times D$.
Every nonzero original numerical mixed class, represented by any
actual mixed lift on $C\times B$, remains nonzero in the Chow
quotient after pullback to $X$, also after extension to $\overline K$.
\end{theorem}

Here general refers to a nonempty Zariski open of pencils, including
when $k=\overline{\mathbb F}_p$.  The assertion concerns their
geometric generic surfaces over $\overline{k(t)}$.  It makes no
minimal-Picard-rank assertion for their closed members over $k$.
We prove this precise quantifier by a finite-monodromy-quotient
argument rather than replace it with a very-general-member assertion.

\subsection{Nodal pencils and their vertical classes}

\begin{lemma}\label{pen:nodal-pencils}
There is a nonempty open of pencils with smooth connected base curve
$D$, whose fibres are smooth surfaces or surfaces with one geometric
ordinary quadratic point.  A resolution of each fibre has zero
first cohomology.  For these pencils $V_C=0$ for every $C$.
\end{lemma}

\begin{proof}
Write $\mathscr P=|mH|$ and $N=\dim\mathscr P$.  Sections separate
second jets at a point: use affine coordinates from the embedding
by $H$, their degree-two products, and a power of a section nonzero
at that point.  They also separate first jets simultaneously at two
distinct points.  To isolate a first jet at one point, multiply a
linear section by the square of a section vanishing at the other
point but nonzero at the first, and then raise to degree $m$ using
nonvanishing factors.

The incidence of a singular point and a member is therefore a
projective bundle over $B$ of dimension $N-1$.  Incidences with two
distinct singular points have dimension at most $N-2$, since they
impose eight independent conditions.  Failure of the quadratic
tangent cone to be a smooth projective conic also imposes at least
one additional condition.  Such conics exist in characteristic two
as well, for instance $xy+z^2=0$.  It follows that the reduced
discriminant $\Delta\subset\mathscr P$ is an irreducible divisor
whose geometric generic member has exactly one ordinary quadratic
point.  This uses the geometric quadratic condition of
\cite[Expos\'e XV, \S1]{SGA7II}; in characteristic two it does not
assert that the associated polar bilinear matrix is nonsingular.
A general line avoids the closures of the exceptional loci of
dimension at most $N-2$.

Bertini and weak Lefschetz give a smooth connected base curve $D$.
The two independent local equations of $D$ show that every member
is smooth along $D$.  Blowing up $D$ leaves each member isomorphic
to its strict transform, since $D$ is Cartier on it; the two blowup
charts also identify the scheme fibres of the pencil morphism.

For a member with quadratic point $x$, blow up $x$ in $B$.  Its
strict transform is smooth and has class $mH-2E_x$.  The graph of
projection from $x$ embeds $\operatorname{Bl}_x B$ in
$B\times\mathbb P^{h^0(H)-2}$, with the second hyperplane class
$H-E_x$.  The displayed class is the restriction of the exterior
ample class with factors $(m-2)H$ and $\mathcal O(2)$, so it is
ample.  Weak Lefschetz gives connectedness and vanishing first
cohomology, because $H^1(B)=0$ and a point blowup preserves $H^1$.
The same assertions for smooth members follow directly.

A mixed vertical cycle lifts, with rational coefficients, to divisors
on the products of $C$ with these smooth resolutions.  For each
integral component, take a closed point above its generic point and
close it to obtain a generically finite lift; divide by its full
degree.  Apply the curve projector to these lifts.  Their mixed
cohomology lies in $H^1(C)\otimes H^1$ of the resolution and is zero.
Their pushforwards are therefore numerically zero, giving $V_C=0$.
\end{proof}

\subsection{Infinite monodromy in the same linear system}

Fix an odd prime $\ell\ne p$.  Let
$\mathscr U=\mathscr P\setminus\Delta$ and let $\Gamma$ be the
compact image of its geometric fundamental group on
$V=H^2$ of a universal smooth member, with coefficients
$\mathbb Q_\ell(1)$.  It preserves the nonsingular surface form.

\begin{lemma}\label{pen:infinite-monodromy}
The group $\Gamma$ is infinite.
\end{lemma}

\begin{proof}
Choose smooth transverse divisors $B_1,B_2,B_3$ of classes
$H,H,(m-2)H$.  Their double curves are smooth connected, and their
triple locus consists of
\begin{equation}\label{disp:pencil-boundary:02}
 a=(m-2)\deg(H^3)\ge2
\end{equation}
distinct points.  Write $s_i$ for the defining sections.  Choose a
smooth member $\tau\in H^0(B,mH)$ avoiding the triple points and
transverse to the double curves.  Over $k[[z]]$ consider
\begin{equation}\label{pen:semistable-degeneration}
 s_1s_2s_3+z\tau=0.
\end{equation}
Its generic fibre is smooth since the same pencil contains a smooth
member.  The central fibre is the reduced union of the three $B_i$.
The total space is regular and strictly semistable except at the
finitely many zeros of $\tau$ on double curves.  There its local
equation is $xy+zw=0$, with $z$ the base parameter.

Blow up the first central component and then the strict transform
of the second.  Near a remaining singular point on the component
$(x,z)$, the two charts are
\begin{equation}\label{disp:pencil-boundary:03}
 x=zu,\quad uy+w=0;
 \qquad z=xv,\quad y+vw=0.
\end{equation}
They are regular; the second has reduced crossing fibre $xv=0$.
Its double curve maps isomorphically to the old double curve.
Away from these points the component is Cartier, so the blowup is
an isomorphism.  Every singularity lies on one of the first two
components, and the original triple points were already semistable
because $\tau$ is a unit there.  We obtain a proper regular strictly
semistable model with three components, three connected double
curves and the same $a$ triple points.  No new fibre component or
triple point is introduced.

Apply the Rapoport--Zink weight spectral sequence.  In total degree
two its bottom restriction row ends with
\begin{equation}\label{disp:pencil-boundary:04}
 E_1^{1,0}=\mathbb Q_\ell^3
       \longrightarrow E_1^{2,0}=\mathbb Q_\ell^a.
\end{equation}
The image is the line of constants: every ordered double curve
contains all the triple points, with the same alternating signs.
Thus $\dim E_2^{2,0}=a-1>0$.  Ito's equal-characteristic theorem
\cite[Theorem 1.1]{ItoWM} gives degeneration at $E_2$ and an
isomorphism
\begin{equation}\label{disp:pencil-boundary:05}
 N^2:E_2^{-2,4}(2)\xrightarrow{\ \sim\ }E_2^{2,0}.
\end{equation}
Its hypotheses are a henselian discrete valuation ring and a proper
strictly semistable model with smooth generic fibre; its residue
field need not be finite.  They apply over $k[[z]]$.
The monodromy logarithm on generic $H^2$ is therefore nonzero.
Finite inertia image would have zero logarithm.  Since this trait
maps into the smooth locus of the same universal system, $\Gamma$
is infinite.
\end{proof}

\begin{lemma}[Finite invariant subspaces are fixed]
\label{pen:finite-subspace}
If $W\subset V$ is a $\Gamma$-stable nondegenerate subspace and the
action on $W$ has finite image, then $\Gamma$ acts trivially on $W$.
\end{lemma}

\begin{proof}
At the generic point of $\Delta$, use its strict henselian trait.
The ordinary-quadratic-point theorem
\cite[Expos\'e XV, Proposition 3.1.2]{SGA7II} says that vanishing
cycles have rank one in degree two and are zero in other degrees.
Consequently local inertia fixes the specialization image pointwise
with codimension at most one.  If the singular point requires a
purely inseparable residue extension, normalize the trait after
adjoining finitely many such roots.  The absolute Galois group is
unchanged, and the same argument applies.  We use full inertia,
including wild inertia.

An orthogonal transformation over $\mathbb Q_\ell$ fixing a hyperplane
pointwise is the identity or a reflection.  If the hyperplane is
degenerate, its perpendicular is an isotropic line $\mathbb Q_\ell v$ inside it.
For a complementary vector $w$, the difference must be $cv$;
preservation of $w^2$ forces $2c(w,v)=0$, hence the identity.
Otherwise its action on the orthogonal line is $1$ or $-1$.
The inertia image is therefore trivial or generated by one reflection.

The closed normal subgroup generated by this image is all of
$\Gamma$.  Indeed a finite quotient killing it gives a finite
\textit{\'etale} cover of $\mathscr U$ unramified at the generic
point of the unique boundary divisor.  Normalize projective space
in that cover.  Purity of the branch locus extends it \textit{\'etale}
across the boundary, and projective space has trivial geometric
fundamental group.  This is the usual purity theorem; see
\cite[Tag 0BMB]{Stacks}.  All finite quotients of the indicated
profinite quotient are trivial, proving the claim.

By Lemma~\ref{pen:infinite-monodromy}, a nonidentity reflection
$\sigma$ therefore exists, and its conjugates topologically generate
$\Gamma$.  If the finite action on $W$ were nontrivial, a conjugate
$\sigma'$ would move a vector of $W$.  Its rank-one difference line
$(\sigma'-1)V$ would then lie in $W$.  By invariance, the difference
lines of all generating reflections would lie in $W$.  They fix
$W^\perp$ pointwise.  The whole group would act trivially on
$W^\perp$ and through a finite group on $W$, contradicting its
infinitude.
\end{proof}

\subsection{A single finite quotient and a general line}

\begin{lemma}[Finite detection of a compact linear image]
\label{pen:finite-detection}
Let $\Gamma\subset\operatorname{GL}_r(\mathbb Z_\ell)$ be closed,
with $\ell$ odd.  There is a finite quotient of $\Gamma$ such that
any closed subgroup surjecting onto that quotient equals $\Gamma$.
\end{lemma}

\begin{proof}
Let $\Gamma_j$ be the kernel of reduction modulo $\ell^j$, for
$j\ge1$.  The map $1+\ell^jA\mapsto\overline A$ identifies
$\Gamma_j/\Gamma_{j+1}$ with a vector subspace $W_j$ of a fixed
matrix space over $\mathbb F_\ell$.  The binomial expansion gives
\begin{equation}\label{disp:pencil-boundary:06}
 (1+\ell^jA)^\ell\equiv1+\ell^{j+1}A
                     \pmod {\ell^{j+2}},
\end{equation}
also for $j=1,\ell=3$.  Hence $W_j\subseteq W_{j+1}$, and these
spaces stabilize for $j\ge j_0$.  Suppose a closed subgroup $M$
surjects onto $\Gamma/\Gamma_{j_0+1}$.  Then $M\cap\Gamma_{j_0}$
supplies every class in $W_{j_0}$, and successive powers supply
every class at each higher level.  Correcting one congruence level
at a time shows that $M$ surjects onto every congruence quotient
of $\Gamma$.  Thus it is dense, and closedness gives equality.
\end{proof}

\begin{lemma}[The full image on general pencils]
\label{pen:general-line}
For all lines in a nonempty Zariski open of the Grassmannian, the
monodromy image of $\mathscr U$ restricted to the line is $\Gamma$.
\end{lemma}

\begin{proof}
Choose a $\Gamma$-stable lattice and the finite quotient in
Lemma~\ref{pen:finite-detection}.  It defines a connected finite
\textit{\'etale} cover of $\mathscr U$, which is smooth and integral.
Its pullback hyperplane system is base point free.  In dimension
at least two, two hyperplanes cutting a codimension-two linear
space meeting the target open have a codimension-two preimage
component on which a third linear form is nonzero.  These are the
hypotheses of geometric irreducibility in Bertini,
\cite[Lemma 37.32.3, Tag 0G4F]{Stacks}.

Apply the lemma successively along a geometric generic flag,
stopping at dimension one.  The generic flag dominates the
Grassmannian of lines.  The cover over the geometric generic
line is geometrically irreducible, and this property spreads to
a nonempty open of the Grassmannian.  On any line in that open,
connectedness of the pulled-back finite cover means that its
fundamental group surjects onto the selected finite quotient.
Its full $\ell$-adic image is compact and hence closed, so
Lemma~\ref{pen:finite-detection} identifies it with $\Gamma$.
Only one finite cover was used; no countable intersection of
open sets is involved.
\end{proof}

\subsection{Divisor descent and the unchanged original Gram matrix}

\begin{proof}[Proof of Theorem~\ref{pen:main}]
Choose a pencil in the intersection of the opens of
Lemmas~\ref{pen:nodal-pencils} and \ref{pen:general-line}.  The
absolute Galois group of $K=k(\mathbb P^1)$ surjects onto the
fundamental group of its smooth open.  Hence
\begin{equation}\label{disp:pencil-boundary:07}
 W=\operatorname{NS}(S_{\overline K})\otimes\mathbb Q_\ell
       \subset V
\end{equation}
is $\Gamma$-stable.  It is nondegenerate by the surface divisor
index theorem and has finite action because a divisor basis is
defined over a finite extension.  Lemma~\ref{pen:finite-subspace}
makes the action trivial.  Moreover $H^1(S_{\overline K})=0$
by weak Lefschetz.  Thus rational Picard classes are the same as
rational N\'eron--Severi classes.  Norming a geometric divisor
from a finite field of definition and dividing by its full degree
descends its class to $K$.  Equality of the descended and original
classes follows from the injective divisor cycle-class map; any
purely inseparable degree is included in the norm.

Close these divisors on the smooth total space $X$, where their
closures are Cartier.  The Picard group of the blowup adds to
$v^*\operatorname{Pic}(B)$ only the exceptional divisor.  On a
generic member its restriction is $D$, cut out by another member
of $|mH|$, hence comes from $B$.  This proves
\eqref{pen:picard-equality}.  In the horizontal construction the
splitting extension may now be $K$ itself, so $T=P$ and the mixed
numerical divisor space on $C\times P$ is zero.  Hence $H_C=0$.
Lemma~\ref{pen:nodal-pencils} already gives $V_C=0$.

The blowup formula preserves universal rational triviality of
zero-cycles, so Theorem~\ref{rem:chow-sequence} applies to $X$.
Write $j:F\hookrightarrow X$ for the exceptional divisor and
$p:F\to D$ for its ruling.  On the product with $C$, the actual
blowup maps are $v^*$ and $j_*p^*$, with the identity on $C$
understood.  They commute with $\Pi_1^C$.  Their numerical mixed
images are orthogonal: projection formula reduces the cross term
to $p_*p^*=0$ in the relevant degree.  Self-intersection gives
\begin{equation}\label{pen:exceptional-form}
 \deg\bigl((j_*p^*\delta)(j_*p^*\epsilon)\bigr)
          =-\deg_{C\times D}(\delta\epsilon),
\end{equation}
using $c_1(N_{F/X})=-c_1(\mathcal O_F(1))$ and
$p_*c_1(\mathcal O_F(1))=1$.  This is positive definite on mixed
numerical divisors by the surface index theorem; their space is
$\operatorname{Hom}^0(J(C),J(D))$.  Pullback preserves the entire
old mixed form by projection formula.  The actual blowup formula
spans the whole mixed Chow group.  The two computed nondegenerate,
orthogonal blocks therefore give its full numerical quotient;
no additional numerical class is discarded.  Since $r_C$ is an
isomorphism when $H_C=V_C=0$, this proves
\eqref{pen:full-remainder} with its asserted pairing.

Finally the Chow restriction map is independent of the actual
mixed representative by Theorem~\ref{rem:chow-sequence}, and is
injective here on $M_C$.  Thus every nonzero old numerical class
survives for every actual mixed lift.  The transfer assertion of
that theorem gives survival after extension to $\overline K$.
\end{proof}

\begin{corollary}[Preservation of each prescribed test matrix]
\label{pen:gram-preservation}
Let $w_1,\ldots,w_s$ be actual mixed cycles on $C\times B$ with
linearly independent numerical classes, and put
\begin{equation}\label{disp:pencil-boundary:08}
 \rho_i=r_C\bigl((1_C\times v)^*w_i\bigr).
\end{equation}
Then the $\rho_i$ remain independent in the actual quotient after
algebraic extension of $K$, and
\begin{equation}\label{pen:gram-identity}
 (\rho_i,\rho_j)_{\mathcal R}=\deg_{C\times B}(w_iw_j).
\end{equation}
Thus every original prescribed test matrix occurs unchanged in
the remainder of one pencil.
\end{corollary}

\begin{proof}
Use the isometric first summand of \eqref{pen:full-remainder},
followed by its actual restriction isomorphism.  Algebraic base
extension is injective by Theorem~\ref{rem:chow-sequence}.
\end{proof}

For example, suppose $\pi:J(C_0)\twoheadrightarrow A_B$ is the
chosen generating homomorphism, $L$ is a reference polarization,
and $T=\phi_L^{-1}\phi_{\theta_B}$.  If the minimal polynomial of
$T$ has degree $d$, the actual lifts of $T^i\pi$, $0\le i<d$,
remain independent and retain their prescribed Gram matrix.
A relation would yield a polynomial of degree below $d$ whose
composition with the surjection $\pi$ is zero, contradicting
minimality.  None of these nonzero combinations can be eliminated
by horizontal and vertical cycles on the pencil above.

The monodromy principle is classical: the generic-pencil
algebraic vanishing-cohomology dichotomy is already part of
\cite[Expos\'e XIX, Theorem 1.4]{SGA7II}.  The argument above
records the particular open-pencil version needed for the actual
Chow comparison.  Ji's theorem \cite[Theorem 1.1]{JiNL}, concerning
very general closed members with its stated degree and field
hypotheses, has a different quantifier and is not used to supply
this step.  The preservation statement here concerns the entire
specified Gram matrix in the actual quotient.

The theorem is an obstruction to discarding the Chow remainder
in this method.  It does not determine the sign of the retained
matrix, produce a negative cycle, or rule out special fibrations
with smaller remainders.

\section{An integral positive class with nonzero Chow remainder}
\label{sec:positive-remainder-example}

The remainder need not vanish even for a rational total threefold. This
example calibrates the assertion by an actual integral square. Its
prescribed polarization is classical; it is not a new positivity range.

\begin{proposition}\label{ex:positive-six}
There exist an algebraically closed field $k$ of characteristic five, a
smooth projective rational threefold $f:X\to\PP^1$, a pointed smooth curve
$(C,c_0)$ of genus three, and an integral mixed cycle
$W\in\CH^2(C\times X)$ such that the generic fibre $S$ is a smooth quartic
K3 surface and $\deg(W^2)=6$. The restriction to $C\times S$ is
homologically trivial after passage to $\overline{k(t)}$, but its
further restriction is nonzero in
\begin{equation}\label{ex:nonzero-remainder}
 \CH_0(S_{k(t)(C)})_{\Q}/\operatorname{im}\CH_0(S)_{\Q}.
\end{equation}
\end{proposition}
\begin{proof}
Let $k_0=\overline{\F_5(a_\alpha)}$, with $35$ algebraically independent
quartic coefficients, and put
$S_0=V(\sum a_\alpha x^\alpha)\subset\PP^3_{k_0}$.
The geometric generic quartic is smooth, with Picard rank one and second
Betti number $22$. For the Picard rank, apply Theorem~\ref{pen:main} to
$B=\PP^3$ and $m=4$, then use the specialization injection for divisor
classes from the full linear system to the generic member of that
pencil. This is also a case of the classical geometric generic
Noether--Lefschetz result. Thus $H^2(S_0)$ is not spanned by divisors. No assertion
about all closed quartics over $\overline{\F}_5$ is involved.

Fix a general $s_0\in S_0(k_0)$ and let $P\simeq\PP^2$ parametrize planes
through $s_0$. Over $K_0=k_0(P)$ the generic plane section $D$ is a smooth
geometrically integral plane quartic. Set $k=\overline{K_0}$, $C=D_k$ and
$c_0=s_0$. The incidence of points on these sections is a $\PP^1$-bundle
over $S_0$ away from $s_0$, so $K_0(D)=k_0(S_0)(u)$. We claim
\begin{equation}\label{ex:generic-point-nonzero}
 [\eta_C]-[s_0]\ne0\quad\text{in }\CH_0((S_0)_{k(C)})_{\Q}.
\end{equation}
A contrary rational equivalence descends to a finite algebraic extension
of $K_0(D)$. Transfer with the full, possibly inseparable, degree gives
vanishing over $K_0(D)$. Pullback under a purely transcendental extension
is injective on Chow groups, by spreading a relation over an open of the
affine line and specializing at a rational point. Therefore
$[\eta_{S_0}]-[s_0]$ would vanish over $k_0(S_0)$. Localization and
transposition would give a rational diagonal decomposition through
curves, forcing $H^2(S_0)$ to be algebraic, a contradiction.

Put $B=\Bl_C\PP^3_k$, with exceptional divisor $j:E\hookrightarrow B$
and projection $p:E\to C$. The blowup formula preserves the zero-cycle
degree isomorphism after every extension. Define
\begin{equation}\label{ex:integral-family}
 \begin{split}
 \delta_C&=\Delta_C-[c_0]\times C-C\times[c_0],\\
 W_B&=(1_C\times j)_*(1_C\times p)^*\delta_C.
 \end{split}
\end{equation}
Its $c_0$-fibre and pushforward to $B$ vanish in Chow. Since $C$ is Cartier
on $S_0$, the strict transform of $S_0$ is the same surface, and it meets
$E$ along the section $C$ with multiplicity one. Restriction is
\begin{equation}\label{ex:surface-restriction}
 [\Gamma_{C\to S_0}]-C\times[s_0]-[c_0]\times[C].
\end{equation}
Its generic $C$-fibre is \eqref{ex:generic-point-nonzero}, whereas its
cohomology is zero by $H^3(S_0)=0$. For $\xi=c_1(\mathcal O_E(1))$, we
have $c_1(N_{E/B})=-\xi$ and $p_*\xi=1$. Self-intersection gives
\begin{equation}\label{ex:exceptional-square}
 \deg(W_B^2)=-\deg(\delta_C^2)=2g(C)=6.
\end{equation}
Indeed $\Delta_C^2=2-2g(C)$, each diagonal--axis intersection is one, and
the two axes intersect once.
Write $S_0=V(F_4)$ and $C=V(F_4,H_0)$. Choose a cubic $G_3$ such that
$\Gamma=V(F_4,G_3)$ is smooth and transverse to $C$. It is connected,
has genus $19$, and meets $C$ in $12$ points. On $B$ take the strict
transforms of the pencil $F_4+tH_0G_3=0$. Its residual base is the smooth
strict transform $\Gamma_B\simeq\Gamma$: in the chart $F_4=H_0u$ the base
ideal is $(u,G_3)$, and the other chart has a unit among its generators.
Thus $g:X=\Bl_{\Gamma_B}B\to B$ resolves the pencil. The total space is
smooth, projective and rational. Every smooth quartic member is unchanged
as a surface because both centres are Cartier on it. The fibre at zero
is $S_0$, and the generic fibre is a smooth quartic K3 surface.

Take $W=(1_C\times g)^*W_B$ using refined pullback. It remains integral
and mixed, and projection formula preserves \eqref{ex:exceptional-square}.
Its restriction to a smooth member is the corresponding expression
\eqref{ex:surface-restriction}, hence is homologically trivial. If its
generic $C$-fibre were zero in rational Chow on the generic surface,
smooth specialization at $t=0$ over $k(C)$ would contradict
\eqref{ex:generic-point-nonzero}.

Quotienting by constants does not remove it. If a normalized mixed $Z$
on $C\times S$ restricts generically to $a\in\CH_0(S)_{\Q}$,
localization expresses $Z-C\times a$ as divisor classes supported over
closed points of $C$. Refined restriction to $c_0$ kills these terms,
including the $c_0$-supported term because its normal line is trivial.
Since $Z_{c_0}=0$, we get $a=0$. The preceding nonvanishing proves
\eqref{ex:nonzero-remainder}.
\end{proof}

\begin{remark}
The specified class on $\operatorname{Ab}^2(B)\simeq J(C)$ is the usual
Jacobian polarization, as the exceptional correspondence verifies.
Positivity for rational threefolds is already known
\cite[\S3.5]{Wittenberg2026}. This example separates a nonzero actual
Chow remainder from a negative direction; it supplies neither a new
principal-polarization theorem nor a counterexample to positivity.
\end{remark}

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\begingroup
\raggedright

\endgroup
\end{document}